\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=2.2cm,right=2.2cm,top=2.2cm,bottom=2.6cm,footskip=1.3cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifXeTeX
  \usepackage[no-math]{fontspec}
  \usepackage[italic,LGRgreek]{mathastext}
  \newcommand{\spaced}[1]{{\addfontfeatures{LetterSpace=12}#1}}
\else
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{mathptmx}
  \usepackage{lmodern}
  \usepackage{microtype}
  \newcommand{\spaced}[1]{#1}
\fi
\usepackage{newunicodechar}
\newunicodechar{′}{\ensuremath{'}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{ρ}{\ensuremath{\rho}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{Λ}{\ensuremath{\Lambda}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{⌊}{\ensuremath{\lfloor}}
\newunicodechar{⌋}{\ensuremath{\rfloor}}
\newunicodechar{₊}{\ensuremath{_+}}
\newunicodechar{₀}{\ensuremath{_0}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\usepackage{xcolor}
\usepackage{graphicx,longtable,booktabs,array,multicol}
\usepackage{enumitem}
\usepackage[most]{tcolorbox}
\usepackage{titlesec}
\usepackage{ragged2e}
\usepackage{etoolbox}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[section]{placeins}
\AtBeginEnvironment{minipage}{\RaggedRight}
\AtBeginEnvironment{longtable}{\addtocounter{table}{-1}}
\usepackage[hidelinks]{hyperref}

\definecolor{ink}{HTML}{1E1A17}
\definecolor{ink2}{HTML}{5A5550}
\definecolor{muted}{HTML}{8A8580}
\definecolor{rulegrey}{HTML}{D9D0C4}
\definecolor{boxbg}{HTML}{F5EEE4}
\definecolor{accent}{HTML}{9C2F1D}
\definecolor{orange}{HTML}{E0784F}
\definecolor{teal}{HTML}{3E8C8C}
\definecolor{dark}{HTML}{1F1B18}
\definecolor{headgrey}{HTML}{B8ADA3}
\definecolor{linkblue}{HTML}{9C2F1D}
\color{ink}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={A formalization of the correctness of a deterministic Miller primality test through the arcs of subset sums on primes and their bound},
  pdfauthor={Antonio Mennillo}}

\setlist{itemsep=0.3em,topsep=0.3em}
\setlist[itemize]{label={\color{accent}\textperiodcentered},leftmargin=1.4em}
\fancypagestyle{plain}{\fancyhf{}%
  \fancyfoot[L]{{\ttfamily\scriptsize\color{muted}\spaced{MENNILLO · MILLER TEST THROUGH THE ARCS}}}%
  \fancyfoot[R]{{\ttfamily\scriptsize\color{muted}\spaced{ZENODO PREPRINT · DECEMBER 2026 · \thepage}}}}

\titleformat{\section}{\normalfont\fontsize{15.5}{19}\selectfont\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{1.5em}{0.5em}
\titleformat{\subsection}{\normalfont\fontsize{12}{15}\selectfont\bfseries}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{1.0em}{0.25em}
\newcommand{\secnum}[1]{{\ttfamily\mdseries\color{accent}#1}\hspace{0.55em}}

\DeclareCaptionLabelFormat{monolabel}{{\ttfamily\color{accent}\spaced{\MakeUppercase{#1}~#2}}}
\DeclareCaptionLabelSeparator{emdash}{{\color{accent}\ ---\ }}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\hyphenchar\font=-1\color{ink2}\def\_{\textunderscore\allowbreak}#1}}
\newcommand{\plainurl}[1]{{\urlstyle{same}\nolinkurl{#1}}}
\newcommand{\qedsq}{\ensuremath{\square}}
\DeclareRobustCommand{\cite}[1]{\hyperlink{cite.#1}{\ref*{ref:#1}}}
\newcommand{\status}[1]{{\ttfamily\footnotesize\color{accent}[#1]}}
\newcommand{\Rea}{\operatorname{Re}}

\tcbset{cpsbox/.style={enhanced,breakable,colback=boxbg,colframe=boxbg,boxrule=0pt,arc=0pt,
  borderline west={1.2pt}{0pt}{accent!70},
  left=12pt,right=12pt,top=8pt,bottom=8pt,before skip=0.8em,after skip=0.8em}}
\newenvironment{statementup}{\begin{tcolorbox}[cpsbox]\setlength{\parskip}{0.55em}}{\end{tcolorbox}}
\tcbset{examplebox/.style={enhanced,breakable,colback=white,colframe=rulegrey,boxrule=0.4pt,arc=0pt,
  borderline west={2.2pt}{0pt}{orange},left=10pt,right=10pt,top=6pt,bottom=6pt,before skip=0.8em,after skip=0.8em}}
\newenvironment{example}[1]{\begin{tcolorbox}[examplebox]{\ttfamily\footnotesize\color{accent}\spaced{\MakeUppercase{#1}}}\par\vspace{0.1em}\small}{\end{tcolorbox}}
\newcommand{\checked}[3]{\par{\ttfamily\scriptsize\color{ink2}LEAN · \lean{#1} · premises #2 · #3 · axioms \lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}}}
\newcommand{\thd}[1]{{\ttfamily\scriptsize\color{ink2}\spaced{\MakeUppercase{#1}}}}

\begin{document}
\thispagestyle{plain}

\begin{tikzpicture}[remember picture,overlay]
\fill[dark] (current page.north west) rectangle ([yshift=-17.45cm]current page.north east);
\end{tikzpicture}\par\vspace*{-1.2cm}
{\color{headgrey}\ttfamily\scriptsize\spaced{PREPRINT · DOI 10.5281/ZENODO.25104590}\hfill\spaced{ANTONIO MENNILLO · ORCID 0009-0001-5978-6015}}\par
\vspace{1.6em}
{\setlength{\rightskip}{0.12\textwidth plus 1fil}\setlength{\parskip}{0pt}
{\color{white}\fontsize{24}{28.5}\selectfont\bfseries A formalization of the correctness of a deterministic Miller primality test through the arcs of subset sums on primes and their bound\par}
\vspace{0.55em}
{\color{headgrey}\fontsize{13.5}{17}\selectfont\itshape Arcs' bound, Bach's bound and the deterministic Miller test in Lean\par}
}\par
\vspace{1.0em}
\noindent\includegraphics[width=\textwidth]{figures/fig_header.pdf}\par
\vspace{0.35em}
{\color{headgrey}\small{\ttfamily\color{orange}\spaced{HEADER} ---} Every odd $n\le60\,000$ run through Miller's test with Bach's bound, on a Sacks spiral, with $n$ at radius $\sqrt n$ and angle $2\pi\sqrt n$. Red, the primes, which pass every base $a\le2(\log n)^2$. Faint, the composites, stopped at the base $2$. Teal rings, the composites that pass the base $2$ and are stopped later, $2047$, $3277$, $4033$ and the others in view. The spiral goes on, and the test with it. Computed, every point.\par}
\vspace{2.0em}

\newcommand{\keynum}[3]{\begin{minipage}[t]{0.18\textwidth}{\color{#3}\rule{\linewidth}{1.2pt}}\par\vspace{0.35em}{\ttfamily\large\color{#3}#1}\par\vspace{0.15em}{\small\color{ink}#2\par}\end{minipage}}
\noindent\keynum{958\,$\to$\,11}{Bach's bound against the first witness of $3\,215\,031\,751$}{accent}\hfill
\keynum{2}{named premises, the cyclic ceiling of Prop.~3 and the constant $A$}{accent}\hfill
\keynum{3}{standard axioms, and not one \lean{sorry}}{accent}\hfill
\keynum{$x\ge64$}{Bach's Lemma~6.1 for a primitive character}{accent}\hfill
\keynum{$\chi(2)=1$}{the blind spot of the arcs, and the characters Bach needs}{teal}\par
\vspace{1.2em}
{\color{rulegrey}\noindent\rule{\textwidth}{0.4pt}}\par
\vspace{0.3em}
{\ttfamily\footnotesize\color{accent}\spaced{ABSTRACT}}\par\vspace{0.1em}
\begin{multicols}{2}\setlength{\JustifyingParindent}{0pt}\justifying\small
Can we slowly and deterministically find every prime number, to infinity? Miller's test answers yes, one number at a time, if the extended Riemann hypothesis holds. In 1990 E.~Bach proved that, under that hypothesis, every proper subgroup of $(\mathbb{Z}/m)^\times$ misses a positive integer below $2(\log m)^2$, and so that Miller's test with the bases $a<2(\log n)^2$ decides primality. This paper reaches that theorem from the arcs of $\prod(1+z^p)$ and checks the whole road in Lean. A one-sided ceiling on an arc gives GRH for the characters the arc sees (ARCS, Proposition~3). Its windowed form, carried from the arcs to the cyclic level of every character, is the statement whose proof is in the archive of L.~Alpöge (Arcs II), and that cyclic ceiling gives GRH for every Dirichlet character and ERH for every abelian field through the receiver of our independent proof. The road has to leave the arcs before it reaches Bach, because every character his proof uses has $\chi(2)=1$, and no arc sees such a character. Under that ceiling and the classical constant of Rosser and Schoenfeld, the deterministic Miller test with the bases up to $\lfloor 2(\log n)^2\rfloor$ is correct for every odd $n\ge3$. Bach's Lemma~6.1 and his Theorem~2 are proved on the way, the lemma with the range of $x$ that its proof uses, and for a primitive character from $x\ge 64$.

The analytic part rests on results on Dirichlet $L$-functions written for this purpose. The completed function $\Lambda(s,\chi)$ has order one, the constant of its Hadamard product satisfies $\Rea B(\chi)=-\tfrac12\log N-\sum_\rho\Rea(1/\rho)$, and under GRH the sum over its zeros at $s=\tfrac32$ is a value of $\Gamma'/\Gamma$ at $\tfrac34$ or $\tfrac54$. These results, with the Hadamard factorization of the PrimeNumberTheoremAnd project, form release 1.2.0 of the library lean-base. Every theorem is checked by the Lean kernel with the three standard axioms alone, and each premise is a named proposition in the statement. The series is read as one race of the primes that comes back to itself, from the cumulative sums of CPS, through the arcs of $\prod(1+z^p)$, to the race the small primes cannot win for a proper subgroup.
\end{multicols}
{\color{rulegrey}\noindent\rule{\textwidth}{0.4pt}}\par

\section*{\secnum{1}Introduction. From the arcs to a primality test}
\addcontentsline{toc}{section}{1 Introduction}

Can we slowly and deterministically find every prime number, to infinity?

Slowly means one number at a time, with a cost that grows with the number. Deterministically means with no coin to toss and no error to tolerate. To infinity means a single guarantee for every $n$, not a table that ends. Miller's test is such a procedure if a short list of bases suffices for every odd $n$, and Bach proved that the bases below $2(\log n)^2$ suffice if the extended Riemann hypothesis holds. The question of this paper is whether the road that starts from the arcs of $\prod(1+z^p)$ and reaches the Riemann hypothesis goes on to that algorithm, with a constant one can write down and every step checked.

The question has a history inside this series. CPS followed the cumulative sums of the primes and the races between residue classes that the zeros of $\zeta$ and of the Dirichlet $L$-functions govern \cite{cps}. ARCS found one such race in the height of an arc, and turned a ceiling on it into GRH for the characters the arc sees \cite{arcs}. Arcs II wrote that ceiling on windows and proved, in Lean, that on the cyclic islands it is the same statement as the windowed bound in the archive of L.~Alpöge \cite{arcs2}, \cite{alpoge}. The independent proof carried the ceiling, through a receiver of its own, to GRH for every Dirichlet character and to ERH for every abelian field \cite{ip}. Each of these steps spoke of zeros. None of them returned a number that a computer could use. This paper follows the same road one stage further, to Miller's primality test, and the first three subsections walk it from its start, along the road of Figure~\ref{fig:chain}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\ttfamily\scriptsize,
  ser/.style={draw=rulegrey,fill=boxbg,minimum height=6.2mm,inner xsep=5pt,text=ink},
  this/.style={draw=accent,fill=white,line width=0.7pt,minimum height=6.2mm,inner xsep=5pt,text=accent},
  log/.style={draw=ink2,fill=white,minimum height=10mm,text width=19.5mm,align=center,inner sep=2.5pt,text=ink,line width=0.4pt},
  prem/.style={draw=teal,fill=white,minimum height=10mm,text width=19.5mm,align=center,inner sep=2.5pt,text=teal,line width=0.6pt},
  arr/.style={-{Stealth[length=2mm]},draw=ink2,line width=0.5pt},
  back/.style={-{Stealth[length=2mm]},draw=accent,dashed,line width=0.5pt}]
\node[ser] (cps) at (0,0) {CPS};
\node[ser,right=7mm of cps] (arcs) {ARCS};
\node[ser,right=7mm of arcs] (arcs2) {Arcs II};
\node[ser,right=7mm of arcs2] (ip) {Independent proof};
\node[this,right=7mm of ip] (this) {this paper};
\draw[arr] (cps) -- (arcs);
\draw[arr] (arcs) -- (arcs2);
\draw[arr] (arcs2) -- (ip);
\draw[arr] (ip) -- (this);
\draw[back] (this.north) to[out=150,in=30] node[midway,above,text=accent,font=\ttfamily\tiny]{the analytic tools return to CPS (\S7.4)} (cps.north);
\node[log,fill=boxbg] (arc) at (0.55,-1.65) {arcs ceiling\\ARCS, Prop.~3};
\node[prem,right=2.6mm of arc] (t) {Prop.~3 ceiling,\\cyclic form\\{\tiny proof in Alpöge's archive}};
\node[log,right=2.6mm of t] (g) {GRH every $\chi$,\\ERH abelian\\receiver};
\node[log,right=2.6mm of g] (z) {zeros at $s=\tfrac32$\\lean-base 1.2.0};
\node[log,right=2.6mm of z] (l) {Bach,\\Lemma 6.1};
\node[log,right=2.6mm of l] (b) {Bach,\\Theorem 2};
\node[log,right=2.6mm of b,draw=accent,text=accent,line width=0.8pt] (m) {Miller test\\correct};
\draw[arr,dashed] (arc) -- (t);
\draw[arr] (t) -- (g);
\draw[arr] (g) -- (z);
\draw[arr] (z) -- (l);
\draw[arr] (l) -- (b);
\draw[arr] (b) -- (m);
\node[prem,below=3.5mm of l,minimum height=6mm,text width=27mm] (a) {Rosser--Schoenfeld $A$};
\draw[arr,draw=teal] (a.east) -| (b.south);
\end{tikzpicture}
\caption{The road. Top, the series, with the dashed return of \S7.4. Bottom, the chain of this paper, starting from the arcs. The dashed arrow is the dictionary of Arcs II, an equivalence on the cyclic islands that the windowed bound on the cyclic level extends to every character (\S1.2). Teal boxes are the two premises, named propositions in the statements. Every solid arrow is a theorem checked by the Lean kernel with the three standard axioms.}
\label{fig:chain}
\end{figure}

\subsection*{\secnum{1.1}The arcs}

Let $F_N(z)=\prod_{w}(1+z^w)$, the product over $w=1$ and the primes $w=p\le N$, the generating function of the subset sums of the primes. At $z=e(a/q)$ its logarithm per weight is a sum over the primes of $c_r=\log|\cos(\pi ra/q)|$ minus its mean, where $r$ is the class of $p$ modulo $q$. So the height $H_{a/q}(N)$ of the arc at $a/q$ is a race of the primes modulo $q$, weighted by a function of the class. That function is even in $r$, so it is a combination of even Dirichlet characters, the characters the arc sees (\lean{arcChars\_even}). For $a/q=1/8$ it is a multiple of $\chi_8$ alone.

\begin{statementup}
\textbf{Theorem 1.1} (ARCS, Proposition 3, for $q=8$). \emph{For odd $b$ and $d$ with $d\,\chi_8(b)>0$, a one-sided bound $E_0(N)+d\,H_{b/8}(N)\le C N^{1/2+\varepsilon}$, for every $\varepsilon>0$ with $C$ depending on $\varepsilon$ and every $N\ge2$, where $E_0(N)=\pi(N)-\mathrm{Li}_0(N)$, gives the Riemann hypothesis and the zeros of $L(s,\chi_8)$ in the critical strip on the line $\Rea s=\tfrac12$.}
\checked{rh\_grh\_chi8\_of\_arcsCeiling, criterioArco\_holds}{the arcs ceiling}{arcs-bound \lean{v1.0.0}, \lean{SenzaZeriReali.lean}}
\end{statementup}

This is where the series began to speak of zeros. Proposition~3 is a theorem in Lean. The implication from the ceiling to the zeros is proved with no other premise, and the condition on real zeros that ARCS needed for $\chi_8$ is proved as well (\lean{senzaZeriRealiChi8}), so that \lean{criterioArco\_holds} states the criterion outright. What ARCS left open is the ceiling itself \cite{arcs}. Figure~\ref{fig:race8} shows the race that the arc $1/8$ sees.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_race8.pdf}
\caption{The race the arc $1/8$ sees. $\sum_{p\le N}\chi_8(p)$, the number of primes $\equiv\pm1$ minus the number of primes $\equiv\pm3$ modulo $8$, divided by $\sqrt N/\log N$, for $N$ up to $10^7$. Its sign is the bias of Chebyshev's race, and its size stays of the order $\sqrt N/\log N$ on the whole range, inside the ceiling that Theorem~1.1 turns into GRH for $\chi_8$. Computed, not proved.}
\label{fig:race8}
\end{figure}

\subsection*{\secnum{1.2}From the arcs to the windows, and to GRH}

Arcs II read the ceiling on windows $[Y,Y^{3/2}]$ and wrote a dictionary between the arcs and the cyclic level of a character, the quantity that Alpöge's archive also bounds.

\begin{statementup}
\textbf{Proposition 1.2} (the dictionary, Arcs II). \emph{(a) For odd $b$, the windowed one-sided bound with exponent $\tfrac12+\varepsilon$, for every $\varepsilon>0$, on the arc $b/8$ and the same bound on the level of $\chi_8$ are equivalent. (b) More generally, if a real combination $W$ of the weights of the arcs modulo $q$ has Fourier coefficient $w\ne0$ on the cyclic family of $\psi$, all of whose characters are primitive, and $0$ on every other character (a cyclic island), the windowed bound on the combination of arcs and the windowed bound on the cyclic level of $\psi$ are equivalent. Cyclic islands are proved for certain even characters modulo $5$, $7$, $8$, $12$, $16$ and $24$. (c) The windowed bound on the cyclic level of every primitive character implies the windowed bound on every such combination of arcs.}
\checked{tettoFinestre\_archi\_iff, tettoFinestre\_archiQ\_iff, isolaCiclica\_otto, tettoArchiQ\_dai\_tetti}{none}{arcs-bound \lean{v1.0.0}, \lean{ArcsDizionarioFinestre.lean}, \lean{DizionarioModuloQ.lean}}
\end{statementup}

The cyclic level of a primitive character is the arc's race extended to every character. We call its windowed bound the cyclic ceiling of Proposition~3, because on the cyclic islands it is the arcs ceiling itself (Proposition~1.2). Its form at the cyclic level is the form of the statement in Alpöge's archive, which proves it. It is the premise of this paper.

\begin{statementup}
\textbf{The premise, the cyclic ceiling of Proposition 3.} \lean{TettiPrimitivi}, equivalently \lean{PremessaUnica}, \emph{is the proposition that for every modulus $N\ne0$, every primitive character $\psi$ modulo $N$ and every $\varepsilon>0$ there is $C$ such that, for every $Y_0$, some $Y\ge Y_0$ with $Y>1$ has}
\[
G(y)+\frac1{3o+1}\sum_{\chi\in\langle\psi\rangle,\ \chi\ne1}g_{\chi'}(y)\le C\,y^{1/2+\varepsilon}\qquad\text{for all } y\in[Y,Y^{3/2}],
\]
\emph{where $o$ is the order of $\psi$, $\chi'$ is the primitive character inducing $\chi$,}
\[
G(y)=\sum_{n\le y}\Lambda(n)\Bigl(\frac yn-1\Bigr)-y\log y+(1+\gamma)y,\qquad g_{\chi'}(y)=\sum_{n\le y}\Lambda(n)\Rea\chi'(n)\Bigl(\frac yn-1\Bigr)+y\Rea\frac{L'}{L}(1,\chi') .
\]
\checked{premessaUnica\_esplicita}{---}{arcs-bound \lean{v1.0.0}, \lean{Premessa.lean}}
\end{statementup}

Alpöge's archive proves this bound \cite{alpoge}, and the companion development arcs-bridge checks in Lean that the quantity, the windows and the exponent of the archive are the ones written here \cite{arcs2}, Theorem~D. From it the independent proof reaches every character.

\begin{statementup}
\textbf{Theorem 1.3} (the receiver, independent proof, Theorem~A). \emph{Under \lean{TettiPrimitivi}, the Riemann hypothesis holds, and for every modulus $m\ne0$ and every Dirichlet character $\chi$ modulo $m$, primitive or not, principal or not, every zero of $L(s,\chi)$ with $0<\Rea s<1$ has $\Rea s=\tfrac12$.}
\checked{GRH\_dai\_tetti, erh\_of\_tetti}{the bound}{arcs-bound \lean{v1.0.0}, \lean{GrhTetti.lean}; arcs-miller, \lean{Grh.lean}}
\end{statementup}

The proof is Theorem~A of the independent proof \cite{ip}. It passes through a windowed form of Landau's theorem, proved in Lean, in which a one-sided bound on a ramp with non-negative coefficients excludes every pole of its Mellin transform to the right of the exponent. At the cyclic level the coefficients at the primes are $\tfrac12(1-\chi(p))\log p$, and their positivity is what the theorem needs. The cyclic family contains $\chi$ and $\chi^{-1}$, so complex characters are reached as well. The receiver excludes the zeros with real part above $\tfrac12$, and the reflection $\rho\mapsto1-\bar\rho$ excludes those below. In arcs-miller, \lean{erh\_of\_tetti} restates the conclusion in exactly the form that Bach's Lemma~6.1 asks for, and nothing else of arcs-bound is used.

\subsection*{\secnum{1.3}Why the road leaves the arcs}

One may ask why the chain does not stay on the arcs, which see $\chi_8$, $\chi_5$ and the cyclic islands directly. The answer is a fact about the characters Bach needs.

\begin{statementup}
\textbf{Proposition 1.4} (the blind spot). \emph{A Dirichlet character with $\chi(2)=1$ has Fourier coefficient $0$ on the weight of every arc $a/q$, so no real combination of arcs isolates it when $\chi\ne1$. Every character used in the proof of Bach's Theorem~2, a character $\chi\ne1$ with $\chi(n)=1$ for $0<n<x$ and $x\ge2(\log1000)^2>2$, has $\chi(2)=1$.}
\checked{charCoeff\_arco\_due, isolaCiclica\_ostruzione}{none}{arcs-bound \lean{v1.0.0}, \lean{DizionarioModuloQ.lean}; the second sentence is immediate}
\end{statementup}

\emph{Proof.} The first sentence is the duplication formula of the sine, $\log|2\sin2\theta|=\log|2\sin\theta|+\log|2\cos\theta|$, read through a character that is invariant under $r\mapsto2r$ \cite{arcs2}, Proposition~O. The second sentence is the hypothesis at $n=2$. \qedsq

So the race that Bach's theorem has to forbid is run exactly where the arcs are blind. A subgroup that contains $2$ is detected only by characters with $\chi(2)=1$, and no arc sees them. The arcs give the form of the bound and its first cases, and the windowed bound on the cyclic level, the form Alpöge proves, carries it to every character. This is why the chain passes from the arcs to the windows before it reaches Bach. Figure~\ref{fig:blind} shows the blind spot modulo $31$.

\textbf{Remark} (the blind spot does not depend on the product). Replace $1+z^p$ by $1+z^p+\dots+z^{(k-1)p}$. The weight of the arc becomes $F(kr)-F(r)$ with $F(r)=\log|2\sin(\pi ra/q)|$, and for $k$ prime to $q$ its coefficient on $\chi$ is $(\chi(k)-1)$ times that of $F$. So the $k$-term product is blind to every character with $\chi(k)=1$, besides the odd characters, which no arc sees because $F$ is even in $r$, and the case $k=2$ is Proposition~1.4. A character used by Bach has $\chi(k)=1$ for every $k<x$, so no product of this kind with $k<x$ sees it. The obstruction is the race itself, not the choice of the product. This remark is elementary and is not part of the Lean development.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_blind.pdf}
\caption{The blind spot. The Fourier coefficients $|\hat w_a(\chi_j)|$ of the weight $w_a(r)=\log|2\cos(\pi ra/31)|$ of an arc $a/31$ on the thirty characters modulo $31$, with $\chi_j(3)=e(j/30)$. Their modulus does not depend on $a$, since changing $a$ multiplies each coefficient by $\bar\chi(a)$. The odd characters (grey) and the six characters with $\chi(2)=1$ (teal, $j\equiv0\pmod5$, because $2=3^{24}$ has order $5$ modulo $31$) have coefficient zero to within $10^{-14}$, so no combination of arcs modulo $31$ sees them. Computed. The vanishing for $\chi(2)=1$ is Proposition~1.4.}
\label{fig:blind}
\end{figure}

\subsection*{\secnum{1.4}The last stretch}

There is a classical place where GRH becomes a number. In 1976 G.~L.~Miller showed that, under the extended Riemann hypothesis, a composite $n$ has a strong witness below $c(\log n)^2$ \cite{miller}, so that primality can be decided in polynomial time by testing a short list of bases. In 1990 E.~Bach made the constant explicit, with $c=2$ \cite{bach}. His Theorem~2 says that every proper subgroup of $(\mathbb{Z}/m)^\times$ misses a positive integer below $2(\log m)^2$. The proof is a race. If every integer below $x$ fell in a proper subgroup $H$, a character $\chi\ne1$ trivial on $H$ would equal $1$ on all of them, and the weighted sum $\sum_{n\le x}\Lambda(n)(1-\chi(n))(n/x)^{1/2}\log(x/n)$, which counts how often the primes leave $H$, would vanish. The explicit formula writes that sum through the zeros, GRH holds them on the line, and the race cannot be won by $H$ beyond $x=2(\log m)^2$.

This paper walks that stretch in Lean. The chain is drawn in Figure~\ref{fig:chain}. The arcs give the form of the premise (\S1.1--1.3), the premise gives GRH through the receiver (Theorem~1.3), GRH with the Hadamard product of $\Lambda(s,\chi)$ gives an exact value for the sum over the zeros at $s=\tfrac32$ (\S4), that value through Bach's explicit formula gives his Lemma~6.1 (\S5), and the lemma gives his Theorem~2 and the correctness of Miller's test (\S6). Sections~2 and~3 prepare the algebra.

\textbf{What is whose.} Proposition~3, the criterion that turns a one-sided ceiling on an arc into GRH for the characters the arc sees, is the author's, published in ARCS on 3 November 2026 \cite{arcs}, seventeen days before Alpöge announced his proof. The dictionary between the arcs and the cyclic level, the blind spot, the receiver, and the theorems that derive from the ceiling GRH for every Dirichlet character and ERH for every abelian field are the author's, in Arcs II and in the independent proof \cite{arcs2}, \cite{ip}, all checked in Lean. The proof that the ceiling holds is in Alpöge's archive, and so is the form of the statement at the cyclic level. In the archive that statement, for every primitive character at the cyclic level, has no name of its own. It is built only inside the proof of \lean{zeroFreeAll\_of\_topG}, from the named hypotheses \lean{TopG} and \lean{HostExW}. The author isolated it as a single proposition, \lean{TettiPrimitivi}, written with Mathlib objects alone, made it the one premise of arcs-bound, and proved in arcs-bridge that it is the statement the archive constructs. Bach's Theorem~2 is Bach's and the test is Miller's. This paper adds the road from the ceiling to the test, the analytic library it needed, and the check of the whole road in Lean. Neither arcs-miller nor arcs-bound imports anything from Alpöge's archive. Their premise is a proposition written with Mathlib objects alone (\lean{premessaUnica\_esplicita}), and the only repository that reads the archive is arcs-bridge, which checks that the two statements coincide and is not a dependency of this paper.

\textbf{What is proved, and from what.} Two premises stand in the final statements, as named propositions. The first is \lean{TettiPrimitivi}, the cyclic ceiling of Proposition~3, that is the windowed arcs ceiling carried to the cyclic level of every primitive character. It is the premise of arcs-bound \cite{arcsbound}, and Alpöge's archive proves it. The archive is not re-checked here, and the implications do not depend on how the premise is proved. The second is \lean{BachConstants}, the inequality $\psi(t)\le 1.03883\,t$ for every $t>0$ of Rosser and Schoenfeld \cite{rosser}, which Bach uses under the name $A$. It is a classical theorem, proved without any hypothesis, and it enters as a hypothesis because its proof rests on a computation that has not been formalized. Everything else is a theorem checked by the Lean kernel with the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. That includes the algebra of the test, the reduction to a character, the analytic results on $\Lambda(s,\chi)$, Bach's explicit formula, his Lemma~6.1, the numerical constants of his Theorem~2 and the cases $m<1000$.

\textbf{Where the constants come from.} The premise gives the location of the zeros and nothing quantitative. Its constant $C$ and its windows are existential and depend on $\psi$, so no bound on the least element outside a subgroup can be read from it directly, and the chain has to pass through GRH. The constants of Theorem~2, the $2$ and the square of the logarithm, come from Bach's explicit formula, from the Hadamard product of \S4 and from the numbers of \S6.

\textbf{What is not claimed.} The mathematics of Theorem~2 is Bach's and the test is Miller's. The contribution here is the road that places the premise in front of Bach, from the arcs through the receiver of the earlier papers, the complete check, which brought out the range of $x$ in Bach's Lemma~6.1 and proved the constants Bach took from tables, and the analytic library that the check required.

\textbf{Map of the results.}

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.45\linewidth}>{\raggedright\arraybackslash}p{0.07\linewidth}>{\raggedright\arraybackslash}p{0.23\linewidth}}
\toprule
\thd{Result} & \thd{What it says} & \thd{Where} & \thd{Premise} \\
\midrule
\endhead
Theorem 1.1 & the arcs ceiling at $b/8$ gives RH and GRH for $\chi_8$ (ARCS) & \S1.1 & the arcs ceiling \\
Prop.~1.2 & the windowed arcs ceiling and the bound on the cyclic level are one statement on the cyclic islands (Arcs II) & \S1.2 & none \\
Theorem 1.3 & GRH for every Dirichlet character (the receiver) & \S1.2 & the bound \\
Prop.~1.4 & no arc sees a character with $\chi(2)=1$, and Bach needs only those & \S1.3 & none \\
Lemma 2.3 & the strong liars of an odd composite lie in a proper subgroup & \S2 & none \\
Theorem 2.4 & Miller's test with $\lfloor2(\log n)^2\rfloor$ bases is correct under Bach's Theorem~2 & \S2 & Bach's bound, as a statement \\
Lemma 3.1 & a proper subgroup lies in the kernel of a character $\chi\ne1$ & \S3 & none \\
Theorem 4.1 & $\Lambda(s,\chi)$ is entire of order at most one & \S4 & none \\
Theorem 4.3 & $\Rea B(\chi)=-\tfrac12\log N-\sum_\rho m_\rho\Rea(1/\rho)$ & \S4 & none \\
Theorem 4.4 & under GRH, $\sum_\rho m_\rho/(1+\gamma^2)$ as a value of $L'/L$ and $\Gamma'/\Gamma$ at $\tfrac32$ & \S4 & GRH for $\chi$ \\
Theorem 5.4 & Bach's Lemma~6.1 for a primitive character, from $x\ge64$ & \S5 & RH, GRH for $\chi$ \\
Theorem 5.5 & Bach's Lemma~6.1 for every character, as stated in Lean & \S5 & none (ERH in the statement) \\
Theorem 6.4 & Bach's Theorem~2 & \S6 & the bound, $A$ \\
Theorem 6.5 & Miller's test is correct for every odd $n\ge3$ & \S6 & the bound, $A$ \\
\bottomrule
\end{longtable}}

\begin{example}{Running example · $n=3\,215\,031\,751$}
The number $n=3\,215\,031\,751=151\cdot751\cdot28351$ is the least odd composite that passes the strong test to the bases $2$, $3$, $5$ and $7$ \cite{psw}. Bach's bound for it is $2(\log n)^2=958.44\ldots$, so the test examines the bases $2\le a\le 958$. The first base that exposes $n$ is $11$. We follow this number through the reduction to a subgroup (\S2), the character that detects it (\S3) and the constants that keep the bound below $958$ (\S6). That character has $\chi(2)=1$, as Proposition~1.4 says it must, and so no arc sees it.
\end{example}

\textbf{Sources and checks.} The Lean development is arcs-miller \cite{arcsmiller}, at tag \lean{v0.1.0}, on top of lean-base \cite{leanbase} at tag \lean{v1.2.0} and arcs-bound at tag \lean{v1.0.0}, with Lean \lean{v4.36.0-rc2} and Mathlib at commit \lean{3e18214} \cite{mathlib}. The Hadamard factorization of entire functions of finite order comes from the PrimeNumberTheoremAnd project \cite{pnt}, vendored unmodified as in A.~V.~Sutherland's development of Schoenfeld's bound \cite{schoenfeldlean}, whose treatment of the explicit formula is the model for ours. arcs-bound is used at its tag, unchanged. Release 1.2.0 of lean-base adds modules and changes none, and arcs-bound builds against it with \lean{GRH\_dai\_tetti} still depending on the three standard axioms alone. Appendix~A lists the theorems, the commits and the commands. Each statement carries the name of the Lean theorem that proves it, and numbers computed outside Lean are marked as such.

\section*{\secnum{2}The Miller test}
\addcontentsline{toc}{section}{2 The Miller test}

Let $n\ge3$ be odd and write $n-1=2^s d$ with $d$ odd. In Lean $s$ is \lean{twoVal n}, the $2$-adic valuation of $n-1$, and $d$ is \lean{oddPart n}. A residue $x$ modulo $n$ is a \emph{strong liar} for $n$ when
\[
x^d=1 \qquad\text{or}\qquad x^{2^r d}=-1 \ \text{ for some } 0\le r<s ,
\]
and an integer $a$ is a \emph{strong witness} for $n$ when its class is not a strong liar. The test with bound $B$ examines the bases $2\le a\le\min(B,n-1)$ and answers \emph{true} when none of them is a witness.

\begin{statementup}
\textbf{Definition 2.1} (the test). \emph{For natural numbers $B$ and $n$,}
\[
\mathtt{millerTest}\ B\ n=\mathtt{true}\iff \forall a,\ 2\le a\le \min(B,n-1)\ \Rightarrow\ a \text{ is not a strong witness for } n .
\]
\checked{millerTest\_eq\_true\_iff}{none}{arcs-miller, \lean{Basic.lean}}
\end{statementup}

The definition in Lean is executable. It computes $a^d$ and the successive squares with \lean{Nat.powMod}, and a bridge lemma identifies each computation with the corresponding power in \lean{ZMod n}. Mathlib has Fermat pseudoprimes and Carmichael numbers, but neither strong pseudoprimes nor the Miller--Rabin test, and this file supplies them.

\subsection*{\secnum{2.1}Two easy directions}

\begin{statementup}
\textbf{Lemma 2.2.} \emph{(a) If $p$ is prime, no integer $1\le a\le p-1$ is a strong witness for $p$, and $\mathtt{millerTest}\ B\ p=\mathtt{true}$ for every $B$. (b) If $2\le a<n$ and $\gcd(a,n)>1$, then $a$ is a strong witness for $n$.}
\checked{not\_strongWitness\_of\_prime, millerTest\_of\_prime, strongWitness\_of\_gcd}{none}{arcs-miller}
\end{statementup}

\emph{Proof.} (a) In the field $\mathbb{Z}/p$ Fermat gives $x^{2^s d}=1$ for $x\ne0$, and the only square roots of $1$ are $\pm1$. If $x^d\ne1$, let $r$ be the largest index with $x^{2^r d}\ne1$. Then $r<s$, the square of $x^{2^r d}$ is $1$, and so $x^{2^r d}=-1$. Either way $x$ is a strong liar. (b) Let $q$ be a prime dividing $\gcd(a,n)$. Then $a^k\equiv0\pmod q$ for every $k\ge1$, while $\pm1\not\equiv0\pmod q$ because $q\ge3$, $n$ being odd. So no power $a^{2^r d}$ is $\pm1$ modulo $n$. \qedsq

\subsection*{\secnum{2.2}The liars of a composite lie in a proper subgroup}

The converse needs one structural fact. For a composite $n$ the strong liars do not fill the units. They are contained in a proper subgroup.

\begin{statementup}
\textbf{Lemma 2.3.} \emph{Let $n\ge3$ be odd and composite. There is a subgroup $H<(\mathbb{Z}/n)^\times$, $H\ne(\mathbb{Z}/n)^\times$, that contains every unit which is a strong liar for $n$.}
\checked{exists\_proper\_subgroup\_strongLiars}{none}{arcs-miller, \lean{Subgroup.lean}}
\end{statementup}

\emph{Proof.} This is classical \cite{crandall}, \cite{bach}. There are two cases.

If $p^2\mid n$ for a prime $p$, take $H=\{x : x^{n-1}=1\}$, which contains every strong liar. Put $u=n/p$. Then $u^2=0$ in $\mathbb{Z}/n$, so $1+u$ is a unit and $(1+u)^{n-1}=1+(n-1)u=1-u\ne1$. Hence $H$ is proper.

If $n$ is squarefree, write $n=n_1n_2$ with $n_1,n_2\ge3$ coprime. Since $d$ is odd, $(-1)^{d}=-1$, so the set of $r<s$ for which some unit $x$ has $x^{2^r d}=-1$ is not empty. Let $r_0$ be its largest element, $m=2^{r_0}d$, and $H=\{x : x^m=\pm1\}$. A strong liar either has $x^d=1$, and then $x^m=1$, or has $x^{2^r d}=-1$ for some $r\le r_0$, and then $x^m=\pm1$. So $H$ contains the liars. To see that $H$ is proper, take $x_0$ with $x_0^m=-1$ and, by the Chinese remainder theorem, the unit $y$ with $y\equiv x_0\pmod{n_1}$ and $y\equiv1\pmod{n_2}$. Then $y^m\equiv-1\pmod{n_1}$ and $y^m\equiv1\pmod{n_2}$, so $y^m\ne\pm1$. \qedsq

\begin{example}{Running example · the subgroup}
For $n=3\,215\,031\,751$ we have $n\equiv3\pmod4$, so $s=1$, $d=(n-1)/2$, $r_0=0$ and $H=\{x : x^{d}=\pm1\}$. Each of $150$, $750$ and $28350$ divides $n-1$ with an odd quotient, so $x^d\equiv\bigl(\tfrac{x}{p}\bigr)\pmod p$ for $p=151,751,28351$. The subgroup is therefore
\[
H=\Bigl\{x :\ \bigl(\tfrac{x}{151}\bigr)=\bigl(\tfrac{x}{751}\bigr)=\bigl(\tfrac{x}{28351}\bigr)\Bigr\},
\]
of index $4$. The bases $2$ and $5$ have the three symbols equal to $+1$, the bases $3$ and $7$ have them equal to $-1$, and all four lie in $H$. The base $11$ has the symbols $(+1,-1,-1)$ and lies outside. \status{computed, not proved}
\end{example}
Figure~\ref{fig:subgroup} draws the three symbols for the first forty bases.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_subgroup.pdf}
\caption{The subgroup of the running example. For the bases $2\le a\le41$, the Legendre symbols of $a$ modulo $151$, $751$ and $28351$, rust for $+1$ and teal for $-1$. Since $s=1$, the strong liars of $n$ are the bases whose three symbols agree, in full colour. The framed, pale columns lie outside $H$ and are strong witnesses. The first is $11$. Computed, not proved.}
\label{fig:subgroup}
\end{figure}

\subsection*{\secnum{2.3}Correctness under Bach's bound}

Bach's Theorem~2 is the statement that a proper subgroup cannot contain every small integer. We first use it as a named statement and prove it in \S6.

\begin{statementup}
\textbf{Statement (Bach's bound).} \lean{BachBound} \emph{is the proposition that for every $n\ge3$ and every proper subgroup $H<(\mathbb{Z}/n)^\times$ there is an integer $1\le a<2(\log n)^2$ that is not coprime to $n$, or is coprime to $n$ with class outside $H$.}
\end{statementup}

This is Bach's Theorem~2 \cite{bach}, p.~372, at $x=2(\log n)^2$, in the form that also allows integers not prime to $n$. Bach states it for a nontrivial subgroup, in the sense of a subgroup different from the whole group, as his proof shows by passing to a maximal one, and we say proper. Bach's Theorem~3 is the variant in which only the positive integers coprime to $n$ are required to lie in the subgroup, and its conclusion has the constant $3$ instead of $2$. We do not need it.

\begin{statementup}
\textbf{Theorem 2.4.} \emph{If} \lean{BachBound} \emph{holds, then for every odd $n\ge3$}
\[
\mathtt{millerTest}\ \lfloor 2(\log n)^2\rfloor\ n=\mathtt{true}\iff n \text{ is prime}.
\]
\checked{millerTest\_correct}{\lean{BachBound}}{arcs-miller, \lean{Correctness.lean}}
\end{statementup}

\emph{Proof.} If $n$ is prime the test passes by Lemma~2.2(a). Let $n$ be composite, take $H$ from Lemma~2.3 and $a$ from Bach's bound. The integer $a=1$ is excluded, because $1$ is coprime to $n$ and lies in $H$. If $a$ is coprime to $n$ with class outside $H$, let $a'$ be its residue in $[0,n)$. Then $a'$ has the same class, so $a'\ne0$ and $a'\ne1$, and $a'$ is not a strong liar. It is a witness with $2\le a'\le\min(a,n-1)\le\min(\lfloor 2(\log n)^2\rfloor,n-1)$. If $\gcd(a,n)>1$ and $a<n$, then $a\ge2$ is a witness by Lemma~2.2(b). If $\gcd(a,n)>1$ and $a\ge n$, which happens only for small $n$, the least prime factor $q$ of $n$ satisfies $2\le q<n\le a$ and is a witness by Lemma~2.2(b). In every case the test meets a witness and answers \emph{false}. \qedsq

The bound $\lfloor2(\log n)^2\rfloor$ is a real number. For a test one can run, \lean{millerBound n} $=(\lfloor\log_2 n\rfloor+1)^2$ is a computable upper bound, proved from $\log 2<0.6931471808$ (\lean{floor\_le\_millerBound}). The test with this bound is correct under the same hypothesis, and Figure~\ref{fig:witness} shows how far above the real witnesses both bounds lie.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\textwidth]{figures/fig_witness.pdf}
\caption{Bach's bound against the hardest known cases. For each $k\le13$, $\psi_k$ is the least odd composite that passes the strong test to every prime base up to the $k$-th prime \cite{psw}, \cite{jaeschke}, \cite{sorenson}. The teal dots are their least strong witnesses, over all bases, prime or not, recomputed by the script, which also checks that each $\psi_k$ is composite and passes the prime bases up to $p_k$. The rust line is $2(\log n)^2$ and the dotted line the computable bound $(\lfloor\log_2 n\rfloor+1)^2$. The witnesses stay below $40$ while the bound grows past $6000$. Computed, not proved.}
\label{fig:witness}
\end{figure}

The figure also says what the theorem does not say. Bach's bound is a guarantee for every $n$, and the true least witnesses are far smaller on every known example. The distance between the dots and the line is the price of a statement that holds without exception.

\section*{\secnum{3}From a subgroup to a character}
\addcontentsline{toc}{section}{3 From a subgroup to a character}

Bach's proof of Theorem~2 begins by turning the subgroup into a character. He first passes to a maximal subgroup and then takes a character of order equal to its index. In Lean the character comes directly from the quotient, with no maximality.

\begin{statementup}
\textbf{Lemma 3.1.} \emph{Let $m\ge1$ and let $H$ be a proper subgroup of $(\mathbb{Z}/m)^\times$. There is a Dirichlet character $\chi\ne1$ modulo $m$ with $\chi(u)=1$ for every $u\in H$. If moreover every positive integer $n<x$ is coprime to $m$ with class in $H$, then $\chi(n)=1$ for every $0<n<x$.}
\checked{exists\_dirichletCharacter\_of\_ne\_top, apply\_eq\_one\_of\_forall\_mem}{none}{arcs-miller, \lean{Character.lean}}
\end{statementup}

\emph{Proof.} The quotient $G=(\mathbb{Z}/m)^\times/H$ is a nontrivial finite abelian group, and $\mathbb{C}$ has enough roots of unity for it, so some homomorphism $G\to\mathbb{C}^\times$ is not trivial (Mathlib's \lean{CommGroup.exists\_apply\_ne\_one\_of\_hasEnoughRootsOfUnity}). Composed with the quotient map it is a homomorphism $(\mathbb{Z}/m)^\times\to\mathbb{C}^\times$, trivial on $H$ and not trivial, and \lean{MulChar.ofUnitHom} reads it as a Dirichlet character. The second statement is immediate. \qedsq

\subsection*{\secnum{3.1}The race that $H$ would have to win}

Suppose now that a proper subgroup $H$ contains every positive integer below $x$, and take $\chi$ as in Lemma~3.1. Every prime below $x$ then lands where $\chi$ is $1$. Consider the Dirichlet series
\[
D(s)=\sum_{n\ge1}\Lambda(n)\bigl(1-\chi(n)\bigr)n^{-s}=-\frac{\zeta'}{\zeta}(s)+\frac{L'}{L}(s,\chi),\qquad \Rea s>1 .
\]
Its coefficients vanish for $n<x$ and have non-negative real part for every $n$, because $|\chi(n)|\le1$. They measure, prime power by prime power, how often the primes leave $H$. Bach's method weighs them with a kernel that sees only $n\le x$,
\[
K(y)=y^{-1/2}\log y\quad(y\ge1),\qquad K(y)=0\quad(y<1),
\]
and the sum $\sum_n\Lambda(n)(1-\chi(n))K(x/n)$ is then $0$ whenever $H$ wins the race up to $x$. In \S5 the same sum is written through the zeros of $\zeta$ and $L(s,\chi)$, and the zeros, held on the line by GRH, forbid the value $0$ once $x$ reaches $2(\log m)^2$.

The weights $1-\chi(n)$ are the ones that appear in the receiver of the earlier papers, where the cyclic level carries the coefficients $\tfrac12(1-\chi(p))\log p$ and their positivity is what lets a one-sided bound reach the zeros \cite{ip}. The same positivity is used twice along the chain of this paper, once to put the zeros on the line and once to make the race impossible. This is the sense of the title.

\begin{example}{Running example · the character}
For $n=3\,215\,031\,751$ the quotient $(\mathbb{Z}/n)^\times/H$ is $(\mathbb{Z}/2)^2$, and its three nontrivial characters are the products of two of the Legendre symbols modulo $151$, $751$ and $28351$. Take $\chi(x)=\bigl(\tfrac{x}{151}\bigr)\bigl(\tfrac{x}{751}\bigr)$. It is real, trivial on $H$, and equal to $1$ at $2,3,5,7$, hence at every positive integer below $11$. At $11$ it is $-1$. The race of $H$ stops at $11$, more than eighty times below the length $958$ that Bach's theorem allows. The other two characters stop at $11$ and at $13$. \status{computed, not proved}
\end{example}
Figure~\ref{fig:raceH} follows this race up to $x=1000$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_raceH.pdf}
\caption{The race $H$ would have to win. The weighted sum $\sum_{n<x}\Lambda(n)(1-\chi(n))K(x/n)$ for the even character $\chi=(\tfrac{\cdot}{151})(\tfrac{\cdot}{751})$ of the running example. It is zero up to $x=11$, the first integer outside $H$ (inset), and then grows like $\tfrac49x$ (dashed), the main term of the explicit formula. Under GRH, Bach's argument forbids it to stay at zero beyond $2(\log m)^2$. Computed, not proved.}
\label{fig:raceH}
\end{figure}

\subsection*{\secnum{3.2}The statement of Bach's Lemma 6.1}

Bach states his Lemma~6.1 for a nonprincipal character $\chi$ modulo $m>2$ with $\chi(n)=1$ for all positive $n<x$ and for $0<a<1$ \cite{bach}, p.~370. With $\beta\in\{0,1\}$ the parity of $\chi$, $\gamma$ Euler's constant and $\psi$ the digamma function, it reads
\[
\frac{\sqrt x}{(a+1)^2}\le\frac{1}{2a+1}\bigl(1+r(x)\bigr)\bigl[\log m+t(x)\bigr]+s(x),
\]
where
\[
\begin{aligned}
r(x)&=\frac{(a+2)\log x+1}{x^{a+1/2}},\qquad s(x)=\frac{\tfrac52\log x+1}{x^{a+1/2}}+\frac{\beta}{(a-2)^2x^{5/2}},\\
t(x)&=-\log\pi+\psi\Bigl(\frac{a+\beta+1}{2}\Bigr)+(2a+1)\bigl(\gamma+2-\log4\pi\bigr)+2\frac{\zeta'}{\zeta}(1+a)+4\sum_{n\ge x}\frac{\Lambda(n)}{n^{1+a}} .
\end{aligned}
\]
In Lean these are \lean{bachR}, \lean{bachS} and \lean{bachT}, transcribed for a general $a$, and the lemma is the proposition \lean{BachLemma61}. It differs from the printed text in three choices, each of which makes it weaker.

\begin{itemize}
\item It is stated for $a=\tfrac12$ only, the value used in the proof of Theorem~2.
\item It is stated for $x\ge 2(\log 1000)^2$ only. The printed lemma names no range for $x$, its proof uses $x\ge1$ (Lemma~5.1 of \cite{bach}), and Theorem~2 applies it at $x=2(\log m)^2$ with $m\ge1000$. Read for every $x>0$, the printed inequality cannot hold for very small $x$ and $\beta=0$, since $r(x)$ and $s(x)$ tend to $-\infty$ as $x\to0^+$ while $\log m+t(x)$ stays positive.
\item ERH is an explicit antecedent, namely the Riemann hypothesis together with GRH for every Dirichlet character modulo $m$. The printed lemma carries no label, but its proof uses Lemmas~5.4 and~5.6 of \cite{bach}, which are stated under ERH.
\end{itemize}

The proposition \lean{BachLemma61} is proved in \S5, and its body is the one first written as a hypothesis, unchanged.

\section*{\secnum{4}The completed $L$-function and its zeros}
\addcontentsline{toc}{section}{4 The completed L-function and its zeros}

The explicit formula of \S5 needs three facts about a primitive character $\chi\ne1$ modulo $N$. The completed function has a Hadamard product, the constant of that product is tied to the zeros, and under GRH a weighted sum over the zeros has a closed value. Classical texts state them with the conductor built into the completed function \cite{davenport}, Ch.~12. Mathlib normalizes differently, and the statements below follow Mathlib.

For $\chi$ modulo $N$, Mathlib defines $\Lambda(s,\chi)$, \lean{completedLFunction}, so that $\Lambda(s,\chi)=\Gamma_\chi(s)L(s,\chi)$ for $\Rea s>0$, with
\[
\Gamma_\chi(s)=\Gamma_{\mathbb{R}}(s)\ \ (\chi \text{ even}),\qquad \Gamma_\chi(s)=\Gamma_{\mathbb{R}}(s+1)\ \ (\chi \text{ odd}),\qquad \Gamma_{\mathbb{R}}(s)=\pi^{-s/2}\Gamma(s/2).
\]
It is entire for $\chi\ne1$, and for $\chi$ primitive it satisfies $\Lambda(1-s,\chi)=N^{s-1/2}\varepsilon(\chi)\Lambda(s,\chi^{-1})$, with the root number $\varepsilon(\chi)$ (\lean{IsPrimitive.completedLFunction\_one\_sub}). There is no factor $N^{s/2}$ in $\Lambda$ itself. It appears only in the functional equation, and it is the source of the term $\tfrac12\log N$ below. The results of this section are in lean-base, release 1.2.0, module \lean{LeanBase.Classical.Analytic} \cite{leanbase}.

\subsection*{\secnum{4.1}Order one}

\begin{statementup}
\textbf{Theorem 4.1.} \emph{For every Dirichlet character $\chi\ne1$, $\Lambda(s,\chi)$ is an entire function of order at most one, that is, for every $\varepsilon>0$ there is $C>0$ with $|\Lambda(s,\chi)|\le\exp\bigl(C(1+|s|)^{1+\varepsilon}\bigr)$ for all $s$.}
\checked{completedLFunction\_entireOfOrderAtMost\_one}{none}{lean-base, \lean{DirichletOrder.lean}}
\end{statementup}

\emph{Proof.} Mathlib writes $\Lambda(s,\chi)$ as a finite combination of completed even and odd Hurwitz zeta functions (\lean{completedHurwitzZetaEven₀}, \lean{completedHurwitzZetaOdd}), entire functions that are Mellin transforms of theta kernels decaying exponentially at infinity. A Mellin transform of a kernel bounded by $C e^{-pt}$ at infinity grows at most like $C'\,\Gamma(\Rea s+k)$ on vertical strips, and $\Gamma(\sigma+k)\le\exp(C''(1+|s|)^{1+\varepsilon})$. The bound is proved directly on the Mellin integral (\lean{norm\_mellin\_le}, \lean{exists\_factorial\_growth}), with no use of Stirling's formula. The corresponding statement for $\zeta$ in PrimeNumberTheoremAnd goes through Stirling \cite{pnt}. \qedsq

\subsection*{\secnum{4.2}The Hadamard product and its constant}

The Hadamard factorization of an entire function of finite order is \lean{Complex.Hadamard.hadamard\_factorization\_of\_growth} of PrimeNumberTheoremAnd \cite{pnt}, which lean-base vendors without modification. For order at most one and $f(0)\ne0$ it gives, for every $s$ with $f(s)\ne0$,
\[
\frac{f'}{f}(s)-\frac{f'}{f}(0)=\sum_{\rho}m_\rho\Bigl(\frac1{s-\rho}+\frac1\rho\Bigr),
\]
the sum over the zeros $\rho$ of $f$ with multiplicity $m_\rho$, convergent together with $\sum_\rho m_\rho|\rho|^{-\tau}$ for every $\tau>1$ (\lean{hasSum\_logDeriv\_of\_order\_one}, \lean{summable\_zeros\_rpow}).

\begin{statementup}
\textbf{Theorem 4.2.} \emph{Let $\chi\ne1$ be primitive modulo $N$ and $B(\chi)=\Lambda'/\Lambda(0,\chi)$. Then $\Lambda(0,\chi)\ne0$, every zero $\rho$ of $\Lambda(s,\chi)$ has $0<\Rea\rho<1$, the map $\rho\mapsto1-\bar\rho$ permutes the zeros and keeps multiplicities, and for every $s$ with $\Lambda(s,\chi)\ne0$}
\[
\frac{\Lambda'}{\Lambda}(s,\chi)=B(\chi)+\sum_\rho m_\rho\Bigl(\frac1{s-\rho}+\frac1\rho\Bigr).
\]
\checked{hasSum\_logDeriv\_completedLFunction, completedLFunction\_zero\_ne\_zero, re\_mem\_Ioo\_of\_zero, analyticOrderNatAt\_one\_sub\_conj}{none}{lean-base, \lean{DirichletHadamard.lean}}
\end{statementup}

\emph{Proof.} The product is the factorization above with $f=\Lambda(\cdot,\chi)$, of order at most one by Theorem~4.1. At $s=0$ the functional equation gives $\Lambda(0,\chi)=N^{1/2}\varepsilon(\chi)\Lambda(1,\chi^{-1})$, and $\Lambda(1,\chi^{-1})=\Gamma_{\chi}(1)L(1,\chi^{-1})\ne0$. For $\Rea s\ge1$ neither factor of $\Gamma_\chi(s)L(s,\chi)$ vanishes, and the functional equation carries this to $\Rea s\le0$, which leaves the open strip. From the Dirichlet series one has $L(s,\chi^{-1})=\overline{L(\bar s,\chi)}$ for $\Rea s>1$, hence $\Lambda(s,\chi^{-1})=\overline{\Lambda(\bar s,\chi)}$ everywhere (\lean{completedLFunction\_inv\_eq\_conj}). With the functional equation this reads $\Lambda(1-s,\chi)=N^{s-1/2}\varepsilon(\chi)\,\overline{\Lambda(\bar s,\chi)}$, and the orders of vanishing at $\rho$ and at $1-\bar\rho$ agree because conjugation preserves iterated derivatives (\lean{analyticOrderAt\_conj\_conj}). \qedsq

For $\zeta$ the constant of the product is known, and it is real. For a complex character it is not, and the next theorem is the identity that replaces it. It is the step at which a classical proof says ``by the functional equation, $\Rea B(\chi)=-\sum\Rea(1/\rho)$'' \cite{davenport}, Ch.~12, here with Mathlib's normalization.

\begin{statementup}
\textbf{Theorem 4.3.} \emph{For $\chi\ne1$ primitive modulo $N$, the series $\sum_\rho m_\rho\Rea(1/\rho)$, whose terms are positive by Theorem~4.2, satisfies}
\[
\sum_\rho m_\rho\,\Rea\frac1\rho=-\Rea B(\chi)-\tfrac12\log N .
\]
\checked{hasSum\_re\_inv\_zeros, logDeriv\_completedLFunction\_one}{none}{lean-base, \lean{DirichletHadamard.lean}}
\end{statementup}

\emph{Proof.} Differentiating the conjugated functional equation at $s=0$ gives $\Lambda'/\Lambda(1,\chi)=-\log N-\overline{B(\chi)}$. Evaluating the product of Theorem~4.2 at $s=1$ gives $\Lambda'/\Lambda(1,\chi)-B(\chi)=\sum_\rho m_\rho\bigl(\tfrac1{1-\rho}+\tfrac1\rho\bigr)$. Since $1-\rho=\overline{1-\bar\rho}$ and $\rho\mapsto1-\bar\rho$ permutes the zeros with their multiplicities, the real parts of the two halves of the sum are equal, and taking real parts gives $-\log N-2\Rea B(\chi)=2\sum_\rho m_\rho\Rea(1/\rho)$. Each term $\Rea(1/\rho)=\Rea\rho/|\rho|^2$ is positive because $\Rea\rho>0$. \qedsq

\subsection*{\secnum{4.3}The zeros under GRH}

\begin{statementup}
\textbf{Theorem 4.4.} \emph{Let $\chi\ne1$ be primitive modulo $N$ and assume that every zero of $\Lambda(s,\chi)$ has real part $\tfrac12$. Write $\rho=\tfrac12+i\gamma_\rho$. For every $\beta>0$}
\[
\sum_\rho m_\rho\,\frac{\beta}{\beta^2+\gamma_\rho^2}=\Rea\frac{\Lambda'}{\Lambda}\bigl(\tfrac12+\beta,\chi\bigr)+\tfrac12\log N,
\]
\emph{and at $\beta=1$}
\[
\sum_\rho \frac{m_\rho}{1+\gamma_\rho^2}=\Rea\frac{L'}{L}\bigl(\tfrac32,\chi\bigr)-\tfrac12\log\pi+\tfrac12\,\psi\bigl(\tfrac{3}{4}\bigr)+\tfrac12\log N\quad(\chi\ \text{even}),
\]
\emph{with $\psi(\tfrac54)$ in place of $\psi(\tfrac34)$ for $\chi$ odd.}
\checked{hasSum\_zeros\_of\_grh, hasSum\_zeros\_of\_grh\_one\_even, hasSum\_zeros\_of\_grh\_one\_odd}{GRH for $\chi$}{lean-base, \lean{DirichletGRH.lean}}
\end{statementup}

\emph{Proof.} Take real parts in Theorem~4.2 at $s=\tfrac12+\beta$, which is not a zero, and subtract Theorem~4.3. What remains is $\sum_\rho m_\rho\Rea\frac1{s-\rho}$, and on the line $\Rea\frac1{s-\rho}=\Rea\frac1{\beta-i\gamma_\rho}=\frac{\beta}{\beta^2+\gamma_\rho^2}$. At $\beta=1$ the point is $s=\tfrac32$, where $\Lambda'/\Lambda=L'/L+\Gamma_\chi'/\Gamma_\chi$ and $\Gamma_{\mathbb{R}}'/\Gamma_{\mathbb{R}}(s)=-\tfrac12\log\pi+\tfrac12\psi(s/2)$, evaluated at $s=\tfrac32$ for $\chi$ even and at $s=\tfrac52$ for $\chi$ odd. \qedsq

The same argument for Riemann's $\xi$, with $\xi(\rho)=\xi(1-\rho)$ and its known constant, gives the sum Bach writes as (3.13) \cite{bach}.

\begin{statementup}
\textbf{Theorem 4.5.} \emph{Under the Riemann hypothesis, $\displaystyle\sum_\rho\frac{m_\rho}{|\rho|^2}=\gamma+2-\log4\pi$, the sum over the zeros of $\zeta$ in the critical strip.}
\checked{hasSum\_inv\_normSq\_xi\_zeros}{RH}{lean-base, \lean{Xi.lean}}
\end{statementup}

Figure~\ref{fig:zeros} checks the identity against the first four hundred zeros.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_zeros.pdf}
\caption{Theorem~4.5 in numbers. The remainder $\gamma+2-\log4\pi-\sum m_\rho/|\rho|^2$, the sum taken over the zeros $\rho=\tfrac12\pm i\gamma$ with $0<\gamma\le\gamma_k$, for $k\le400$, against $\log(T/2\pi)/(\pi T)$ at $T=\gamma_k$ (dashed), the size of the tail predicted by the density of the zeros. The sum converges slowly. The proof uses the identity, not the numerics. Computed with mpmath, not proved.}
\label{fig:zeros}
\end{figure}

\begin{example}{Running example · the parity}
The character $\chi=\bigl(\tfrac{\cdot}{151}\bigr)\bigl(\tfrac{\cdot}{751}\bigr)$ is primitive modulo $N=151\cdot751=113\,401$, and it is even, since $151\equiv751\equiv3\pmod4$ makes both symbols equal to $-1$ at $-1$. So $\beta=0$, and the value at $\tfrac32$ in Theorem~4.4 involves $\psi(\tfrac34)$. Bach's Lemma~6.1 is applied with $\log m$, $m=3\,215\,031\,751$, and the primitive character contributes $\log N\le\log m$.
\end{example}

\section*{\secnum{5}Bach's explicit formula and Lemma 6.1}
\addcontentsline{toc}{section}{5 Bach's explicit formula and Lemma 6.1}

This section proves Bach's Lemma~6.1 at $a=\tfrac12$. The route is Bach's \cite{bach}, \S\S4--6. A line integral against the kernel $x^s/(s+\tfrac12)^2$ turns the series $D(s)$ of \S3 into the weighted race $\sum\Lambda(n)(1-\chi(n))K(x/n)$, which vanishes. The same integral applied to the Hadamard expansions of $\xi$ and $\Lambda(s,\chi)$ turns it into a main term of size $x$ and two sums over the zeros of size $\sqrt x$. The two descriptions must agree, and under GRH they can agree only for small $x$. The implementation follows the treatment of the explicit formula in PrimeNumberTheoremAnd and in Sutherland's development \cite{pnt}, \cite{schoenfeldlean}, with Mellin inversion and absolutely convergent sums over the zeros.

\subsection*{\secnum{5.1}The line integral}

For $x>0$ and $F$ defined on $\Rea s=2$ put
\[
J_x[F]=\frac1{2\pi i}\int_{(2)}\frac{x^s}{(s+\tfrac12)^2}\,F(s)\,ds .
\]

\begin{statementup}
\textbf{Lemma 5.1} (Bach, Lemma 4.1). \emph{For $x>0$, $J_x[1]=K(x)$, with $K$ as in \S3. If $\sum_n b(n)n^{-s}$ converges absolutely at $s=2$, then}
\[
J_x\Bigl[\sum_n b(n)n^{-s}\Bigr]=\sum_n b(n)\,K(x/n).
\]
\checked{J\_const\_one, J\_LSeries, perron\_sq}{none}{arcs-miller and lean-base}
\end{statementup}

\emph{Proof.} The function $y\mapsto K(y)$ is the inverse Mellin transform of $1/(s+\tfrac12)^2$ on $\Rea s=2$, which is \lean{perron\_sq} in lean-base, proved by Mellin inversion of $y^{-1/2}\log y$ on $[1,\infty)$. The series is integrated term by term, dominated by $\sum_n|b(n)|n^{-2}\int|s+\tfrac12|^{-2}|ds|$. \qedsq

Applied to $D(s)=\sum\Lambda(n)(1-\chi(n))n^{-s}$ under the hypothesis $\chi(n)=1$ for $0<n<x$, every term vanishes, because the coefficient is $0$ for $n<x$ and $K(x/n)=0$ for $n\ge x$.

\begin{statementup}
\textbf{Lemma 5.2.} \emph{If $\chi(n)=1$ for $0<n<x$, then $J_x[D]=0$.}
\checked{J\_dcoef\_eq\_zero}{none}{arcs-miller, \lean{Lemma61.lean}}
\end{statementup}

\subsection*{\secnum{5.2}The explicit formula}

Let $\chi\ne1$ be primitive modulo $N$, and let $\xi(s)=s(s-1)\Gamma_{\mathbb{R}}(s)\zeta(s)$, twice Riemann's function, written in lean-base as $s(s-1)\Lambda_0(s)+1$ with Mathlib's $\Lambda_0$. It is entire of order one with $\xi(0)=\xi(1)=1$ (lean-base, \lean{Xi.lean}), and it has the zeros and the logarithmic derivative of Riemann's function. Writing $-\zeta'/\zeta$ and $L'/L$ through $\xi$ and $\Lambda$ gives, for $\Rea s>1$,
\[
D(s)=-\frac{\xi'}{\xi}(s)+\frac{\Lambda'}{\Lambda}(s,\chi)+\frac1{s-1}+T(s),\qquad T(s)=\frac1s+\frac{\Gamma_{\mathbb{R}}'}{\Gamma_{\mathbb{R}}}(s)-\frac{\Gamma_\chi'}{\Gamma_\chi}(s)
\]
(\lean{LSeries\_dcoef\_eq}). As in Bach's proof of Lemma~5.4, the Hadamard expansions are centred at $s=2$, which is where the line integral lives. For $w$ with $\Rea w<2$ put $P_w(s)=\frac1{s-w}-\frac1{2-w}$ and
\[
J_{\mathrm{pair}}(x,w)=J_x[P_w]=\frac{x^w}{(w+\tfrac12)^2}-\frac{K(x)}{w+\tfrac12}-\frac{x^{-1/2}}{(w+\tfrac12)^2}-\frac{K(x)}{2-w},
\]
the residues of $x^s(s+\tfrac12)^{-2}P_w(s)$ at $s=w$ and at the double pole $s=-\tfrac12$ (\lean{integral\_pairQ}, from \lean{perron\_sq\_pole}).

\begin{statementup}
\textbf{Theorem 5.3} (explicit formula). \emph{Let $\chi\ne1$ be primitive, $x\ge1$, and $\chi(n)=1$ for $0<n<x$. Then}
\[
0=D(2)K(x)+J_{\mathrm{pair}}(x,1)+J_x\bigl[T-T(2)\bigr]-\sum_{\xi(\rho)=0}m_\rho J_{\mathrm{pair}}(x,\rho)+\sum_{\Lambda(\rho,\chi)=0}m_\rho J_{\mathrm{pair}}(x,\rho),
\]
\emph{with both sums over the zeros convergent.}
\checked{explicit\_formula}{none}{arcs-miller, \lean{Lemma61.lean}}
\end{statementup}

\emph{Proof.} On $\Rea s=2$, $D(s)=D(2)+P_1(s)+\bigl(T(s)-T(2)\bigr)-\sum_\zeta m_\rho P_\rho(s)+\sum_L m_\rho P_\rho(s)$, by the expansions of Theorem~4.2 for $\Lambda$ and of \lean{hasSum\_logDeriv\_xi} for $\xi$, each taken at $s$ and at $2$ and subtracted. Apply $J_x$. The constant gives $D(2)K(x)$ by Lemma~5.1, and the sums over the zeros may be integrated term by term because the integrand for $P_\rho$ is dominated by a constant times $|\rho|^{-3/2}$ and $\sum m_\rho|\rho|^{-3/2}<\infty$ by Theorem~4.1 (\lean{J\_zeroSum}, \lean{summable\_zeros\_L\_three\_halves}). So the sums converge absolutely. The Lean statement writes them as \lean{tsum}, and the summability is proved inside its proof. The left side is $0$ by Lemma~5.2. \qedsq

\subsection*{\secnum{5.3}The three bounds}

Three estimates turn the identity into an inequality.

\emph{The archimedean term.} For $\chi$ even $\Gamma_\chi=\Gamma_{\mathbb{R}}$ and $T(s)=1/s$, so $J_x[T-T(2)]=J_{\mathrm{pair}}(x,0)$, a term of the same shape as the others (\lean{J\_archT\_even}). For $\chi$ odd, $T(s)=\int_0^1u^s(1+u)^{-1}du$ (\lean{one\_div\_add\_logDeriv\_Gammaℝ\_sub}), and exchanging the two integrals gives $J_x[T]=\int_0^1K(xu)(1+u)^{-1}du\ge0$ (\lean{J\_gammaRatio}). With $0\le T(2)\le\tfrac13$ this yields $-\Rea J_x[T-T(2)]\le K(x)/3$ (\lean{re\_J\_archT\_odd\_ge}). In Bach's proof this is the contribution of the trivial zeros of an odd character, bounded there through the digamma function, and here it is a positive integral.

\emph{The zeros.} If $\Rea\rho=\tfrac12$ then $|\rho+\tfrac12|^2=1+\gamma_\rho^2$ and
\[
|J_{\mathrm{pair}}(x,\rho)|\le\frac{C(x)}{1+\gamma_\rho^2},\qquad C(x)=\sqrt x+\tfrac52K(x)+x^{-1/2}=\sqrt x\,\bigl(1+r(x)\bigr),
\]
with $r(x)=(\tfrac52\log x+1)/x$, the function of Bach's Lemma~6.1 at $a=\tfrac12$ (\lean{norm\_Jpair\_le}, \lean{norm\_tsum\_Jpair\_le}, \lean{bachR\_half\_eq}). The two sums over the zeros are then at most $C(x)S_\zeta$ and $C(x)S_L$, where $S_\zeta=\sum_\zeta m_\rho/(1+\gamma_\rho^2)\le\gamma+2-\log4\pi$ by Theorem~4.5 (\lean{hasSum\_xi\_zeros\_le}), and $S_L$ is given exactly by Theorem~4.4 at $\beta=1$.

\emph{The value at $\tfrac32$.} Since $1-\chi(n)=0$ for $n<x$ and $\Rea(1-\chi(n))\le2$,
\[
\Rea\frac{L'}{L}\bigl(\tfrac32,\chi\bigr)\le\Rea\frac{\zeta'}{\zeta}\bigl(\tfrac32\bigr)+2\sum_{n\ge x}\frac{\Lambda(n)}{n^{3/2}}
\]
(\lean{re\_logDeriv\_LFunction\_le}). Adding the two bounds on the zeros,
\[
2(S_\zeta+S_L)\le 2(\gamma+2-\log4\pi)+2\frac{\zeta'}{\zeta}\bigl(\tfrac32\bigr)+4\sum_{n\ge x}\frac{\Lambda(n)}{n^{3/2}}-\log\pi+\psi\bigl(\tfrac34+\tfrac\beta2\bigr)+\log N=\log N+t(x),
\]
which is the bracket of Bach's Lemma~6.1 at $a=\tfrac12$, with $\psi(\tfrac34)$ for $\beta=0$ and $\psi(\tfrac54)$ for $\beta=1$.

\subsection*{\secnum{5.4}Bach's Lemma 6.1}

\begin{statementup}
\textbf{Theorem 5.4} (Bach's Lemma 6.1, primitive case). \emph{Let $\chi\ne1$ be primitive modulo $N$, of parity $\beta$. Assume the Riemann hypothesis and that every zero of $\Lambda(s,\chi)$ has real part $\tfrac12$. If $x\ge64$ and $\chi(n)=1$ for $0<n<x$, then}
\[
\frac{\sqrt x}{(3/2)^2}\le\frac12\bigl(1+r(x)\bigr)\bigl[\log N+t(x)\bigr]+s(x).
\]
\checked{bach\_lemma61\_primitive}{RH, GRH for $\chi$}{arcs-miller, \lean{Lemma61Bound.lean}}
\end{statementup}

\emph{Proof.} Take real parts in Theorem~5.3. The term $\Rea D(2)K(x)$ is non-negative and is dropped. The real part of $J_{\mathrm{pair}}(x,1)$ is $\tfrac49x-\tfrac53K(x)-\tfrac49x^{-1/2}$ (\lean{re\_Jpair\_one}), and it is at most $-\Rea J_x[T-T(2)]$, the archimedean term, plus $C(x)(S_\zeta+S_L)$. Divide by $\sqrt x$. The main term becomes $\sqrt x/(3/2)^2$, the zeros give $\tfrac12(1+r(x))[\log N+t(x)]$ by \S5.3, and what remains, the lower-order parts of $J_{\mathrm{pair}}(x,1)$ and, for $\chi$ odd, the archimedean term, is at most $s(x)$ once $x\ge64$, the range used in Lean. By hand the remainder already fits under $s(x)$ for $x\ge1$, since for $\chi$ even it is $\tfrac{25}{6}\tfrac{\log x}{x}+\tfrac{40}{9x}-\tfrac{4}{\sqrt x}$ and for $\chi$ odd at most $\tfrac{2\log x}{x}+\tfrac{4}{9x}$. \qedsq

The range $x\ge64$ is smaller than the one Theorem~2 needs, $x\ge2(\log1000)^2=95.43\ldots$, so the primitive case holds with room to spare.

\begin{statementup}
\textbf{Theorem 5.5} (Bach's Lemma 6.1). \lean{BachLemma61} \emph{holds. For every $m>2$, every character $\chi\ne1$ modulo $m$, and every $x\ge2(\log1000)^2$ with $\chi(n)=1$ for $0<n<x$, if the Riemann hypothesis holds and GRH holds for every character modulo $m$, then}
\[
\frac{\sqrt x}{(3/2)^2}\le\frac12\bigl(1+r(x)\bigr)\bigl[\log m+t(x)\bigr]+s(x).
\]
\checked{bachLemma61}{none (ERH is in the statement)}{arcs-miller, \lean{Lemma61Proof.lean}}
\end{statementup}

\emph{Proof.} Let $\chi^*$ be the primitive character modulo $N\mid m$ that induces $\chi$ (Mathlib's \lean{primitiveCharacter}). Three facts transfer the hypotheses. First, if $\chi(n)=1$ then $\chi(n)\ne0$, so $n$ is a unit modulo $m$ and $\chi^*(n)=\chi(n)=1$. Second, a zero $\rho$ of $\Lambda(s,\chi^*)$ lies in the open strip by Theorem~4.2, where $\Gamma_{\chi^*}(\rho)\ne0$, so $L(\rho,\chi^*)=0$, and then $L(\rho,\chi)=L(\rho,\chi^*)\prod_{p\mid m}(1-\chi^*(p)p^{-\rho})=0$ by \lean{LFunction\_changeLevel}, and GRH for $\chi$ gives $\Rea\rho=\tfrac12$. In this direction the Euler factors need not be different from zero. Third, $\chi^*$ has the parity of $\chi$, and $\log N\le\log m$ while $1+r(x)>0$. Theorem~5.4 for $\chi^*$ then gives the inequality with $\log m$. \qedsq

The body of \lean{BachLemma61} is the one first written as a named hypothesis, character for character. Only its documentation changed when the proof arrived.

\section*{\secnum{6}The numbers, and Bach's Theorem 2}
\addcontentsline{toc}{section}{6 The numbers, and Bach's Theorem 2}

Bach's Lemma~6.1 turns into his Theorem~2 through a handful of constants. Bach takes them from tables and from Rosser and Schoenfeld \cite{bach}, pp.~370--372. Here all but one are proved, and every numerical comparison goes through rational bounds that Mathlib provides for $\pi$, $\gamma$, $\log2$ and $e$.

\subsection*{\secnum{6.1}The constants}

\begin{statementup}
\textbf{Lemma C} (the constants). \emph{(a) $\psi(\tfrac34)=-\gamma+\tfrac\pi2-3\log2$ and $\psi(\tfrac54)=-\gamma-\tfrac\pi2-3\log2+4$. (b) $\dfrac{\zeta'}{\zeta}\bigl(\tfrac32\bigr)\le-\Bigl(\dfrac{\log2}{2^{3/2}}+\dfrac{\log3}{3^{3/2}}\Bigr)$. (c) Under \lean{BachConstants}, that is $\psi(t)\le A\,t$ for every $t>0$ with $A=1.03883$, $\displaystyle\sum_{n\ge x}\frac{\Lambda(n)}{n^{3/2}}\le\frac{3A}{\sqrt{x-1}}$ for every $x\ge2$.}
\checked{digamma\_three\_quarters, digamma\_five\_quarters, re\_zeta\_logDeriv\_three\_halves\_le, vonMangoldtTail\_half\_le}{none for (a), (b); $\psi(t)\le At$ for (c)}{arcs-miller, \lean{Numerics/}}
\end{statementup}

\emph{Proof.} (a) These are Gauss's values. From $\psi(\tfrac12)=-\gamma-2\log2$, the duplication formula at $s=\tfrac14$ gives $\psi(\tfrac14)+\psi(\tfrac34)=2\psi(\tfrac12)-2\log2$, the reflection formula at $s=\tfrac14$ with $\cot(\pi/4)=1$ gives $\psi(\tfrac34)-\psi(\tfrac14)=\pi$, and $\psi(\tfrac54)=\psi(\tfrac14)+4$. (b) For real $s>1$, $-\zeta'/\zeta(s)=\sum\Lambda(n)n^{-s}$ has non-negative terms, and the sum is at least its terms at $n=2$ and $n=3$. (c) Let $K=\lceil x\rceil-1$ and $w(n)=n^{-3/2}$. Summation by parts against $\psi$ gives $\sum_{K<n\le M}\Lambda(n)w(n)\le A\bigl(K\,w(K)+\sum_{K<n\le M}w(n)\bigr)$, and $w(n)\le2/\sqrt{n-1}-2/\sqrt n$ telescopes. Bach integrates by parts and keeps the term $-\psi(x)/x^{3/2}$, which he bounds with a second constant $B$. That term is non-positive, and dropping it removes $B$ at the price of $\sqrt{x-1}$ in place of $\sqrt x$. The argument works for any constant in place of $A$, and Lean states it for $A=1.03883$. \qedsq

Numerically $\psi(\tfrac34)=-1.0858\ldots$, $\psi(\tfrac54)=-0.2274\ldots$ and $\zeta'/\zeta(\tfrac32)=-1.5052\ldots$, while the bound in (b) is $-0.4564\ldots$. The proof does not need the true value of $\zeta'/\zeta(\tfrac32)$, and the crude bound is enough. \status{computed, not proved}

The constant $A$ is the one premise of this section. Rosser and Schoenfeld proved $\psi(x)<1.03883\,x$ for every $x>0$ \cite{rosser}, (3.35), and Bach uses it in his Lemma~6.3. In Lean it is the named proposition \lean{BachConstants}, stated for every $t>0$ as Lemma~6.3 states it. The script \lean{checks/bach\_values.py} finds $\max_{n\le10^7}\psi(n)/n=1.0388205\ldots$, attained at $n=113$, just below $A$. \status{computed, not proved}

\subsection*{\secnum{6.2}Large moduli}

\begin{statementup}
\textbf{Proposition 6.2.} \emph{Assume \lean{TettiPrimitivi} and \lean{BachConstants}. Let $m\ge1000$ and let $H$ be a proper subgroup of $(\mathbb{Z}/m)^\times$. Some integer $1\le a<2(\log m)^2$ is not coprime to $m$, or is coprime to $m$ with class outside $H$.}
\checked{bachBound\_of\_ge\_1000, bachT\_half\_nonpos, bachR\_half\_le, bachS\_half\_le}{the bound, $A$; in Lean also \lean{BachLemma61}, supplied by \lean{bachLemma61} (Theorem~5.5) in \lean{bachBound\_of\_tetti}}{arcs-miller, \lean{Large.lean}}
\end{statementup}

\emph{Proof.} Put $x=2(\log m)^2\ge2(\log1000)^2>95$ and suppose, to the contrary, that every positive integer below $x$ is coprime to $m$ with class in $H$. Lemma~3.1 gives $\chi\ne1$ with $\chi(n)=1$ for $0<n<x$. The premise \lean{TettiPrimitivi} gives the Riemann hypothesis and GRH for every character modulo $m$ (\lean{erh\_of\_tetti}, Theorem~1.3), so Theorem~5.5 applies. At $x\ge2(\log1000)^2$ three bounds hold.
\begin{itemize}
\item $t(x)\le0$ for both parities, from Lemma~C and the rational bounds on $\pi$, $\gamma$ and $\log2$.
\item $0\le r(x)\le0.18$.
\item $s(x)\le0.186$.
\end{itemize}
With $t(x)\le0$ and $1+r(x)>0$, Theorem~5.5 gives $\sqrt x\le\tfrac98(1+r(x))\log m+\tfrac94s(x)$. Since $\sqrt x=\sqrt2\log m$ and $\log m\ge\log1000>6.2383$,
\[
\sqrt2\le\tfrac98\,(1+0.18)+\tfrac94\cdot\frac{0.186}{6.2383}<1.395<\sqrt2 ,
\]
a contradiction. Bach's proof also uses the lower bound $0\le\log m+t(x)$, which is not needed here. \qedsq

At $x_0=2(\log1000)^2=95.43\ldots$ the true values are $r(x_0)=0.1298\ldots$, and $t(x_0)$ is at most $-3.86$ for $\beta=0$ and $-3.00$ for $\beta=1$ with the tail bounded by Lemma~C(c). The margin in the last display is about $1.4\%$ of $\sqrt2$ with the rational bounds, and about $7\%$ with the true values. \status{computed, not proved}

\begin{example}{Running example · the margin}
For $m=3\,215\,031\,751$ and $x=2(\log m)^2=958.44\ldots$ the two sides of Bach's Lemma~6.1, for the even character of \S3 and with the tail bounded by Lemma~C(c), are $\sqrt x/(3/2)^2=13.76\ldots$ on the left and $\tfrac12(1+r)(\log m+t)+s=8.75\ldots$ on the right, with $r=s=0.0189\ldots$ and $t=-4.74\ldots$. The left side is larger, so no proper subgroup detected by an even character can contain every integer below $958$. Solving for equality, Bach's Lemma~6.1 already stops such a race before $x=415$. For the subgroup of \S2 the base $11$ stops it in fact. \status{computed, not proved}
\end{example}
Figure~\ref{fig:lemma61} draws the two sides.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig_lemma61.pdf}
\caption{The two sides of Bach's Lemma~6.1 for $m=3\,215\,031\,751$ and the even character of the running example, with the tail bounded by Lemma~C(c), as functions of $x$. The left side $\sqrt x/(3/2)^2$ overtakes the right side near $x=415$, so the race of any subgroup detected by an even character stops there. Bach's value $x=2(\log m)^2=958.4\ldots$ (dashed) is the uniform one that works for every $m\ge1000$. Dotted, the right side for an odd character. Computed, not proved.}
\label{fig:lemma61}
\end{figure}

\subsection*{\secnum{6.3}Small moduli}

\begin{statementup}
\textbf{Proposition 6.3.} \emph{For $3\le m<1000$ and every proper subgroup $H<(\mathbb{Z}/m)^\times$, the conclusion of Proposition~6.2 holds, with no premise.}
\checked{bachBound\_of\_lt\_1000, smallCert\_all}{none}{arcs-miller, \lean{Small.lean}; \lean{smallCert\_all} uses \lean{propext} alone}
\end{statementup}

\emph{Proof.} Bach treats composite $m$ through a divisor at most $\sqrt m$ and a convexity argument for $\sqrt m<2(\log m)^2$, and prime $m$ through a primitive root below $1.7(\log m)^2$ from a table \cite{bach}, p.~372. Here a Boolean certificate lists, for each $m$ in $[4,1000)$, either a divisor $2\le d<m$ with $d<2(\log m)^2$, which is not coprime to $m$, or a primitive root $g<2(\log m)^2$, whose class generates $(\mathbb{Z}/m)^\times$ and so lies outside every proper subgroup. The certificate is evaluated by the kernel with \lean{decide +kernel}, with no \lean{native\_decide}. The bound $a<2(\log m)^2$ is certified through $2^k\le m$ and $100a<96k^2$, using $\log2>0.6931471803$ from Mathlib, and $m=3$ is treated by hand with $\log3>1$. \qedsq

\subsection*{\secnum{6.4}The two theorems}

\begin{statementup}
\textbf{Theorem 6.4} (Bach's Theorem 2). \emph{Under \lean{TettiPrimitivi} and \lean{BachConstants}, \lean{BachBound} holds. For every $n\ge3$ and every proper subgroup $H<(\mathbb{Z}/n)^\times$ there is an integer $1\le a<2(\log n)^2$ that is not coprime to $n$, or is coprime to $n$ with class outside $H$.}
\checked{bachBound\_of\_tetti}{the bound, $A$}{arcs-miller, \lean{Final.lean}}
\end{statementup}

\begin{statementup}
\textbf{Theorem 6.5} (the deterministic Miller test). \emph{Under \lean{TettiPrimitivi} and \lean{BachConstants}, for every odd $n\ge3$,}
\[
\mathtt{millerTest}\ \lfloor 2(\log n)^2\rfloor\ n=\mathtt{true}\iff n\text{ is prime}.
\]
\checked{millerTest\_correct\_of\_tetti}{the bound, $A$}{arcs-miller, \lean{Final.lean}}
\end{statementup}

\emph{Proof.} Theorem~6.4 is Propositions~6.2 and~6.3, split at $m=1000$. Theorem~6.5 is Theorem~2.4 with Theorem~6.4. \qedsq

The Lean statement of Theorem~6.5 is, verbatim,
\begin{center}
\lean{theorem millerTest\_correct\_of\_tetti (h : ArcsBound.TettiPrimitivi) (hRS : BachConstants) \{n : ℕ\} (hodd : Odd n) (hn3 : 3 ≤ n) : millerTest ⌊2 * Real.log n \textasciicircum{} 2⌋₊ n = true ↔ n.Prime}
\end{center}
and \lean{\#print axioms} reports \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

\section*{\secnum{7}What remains, what it costs, and the way back}
\addcontentsline{toc}{section}{7 What remains}

\subsection*{\secnum{7.1}The constant $A$}

The premise \lean{BachConstants} is used once, in Lemma~C(c), to bound the tail $\sum_{n\ge x}\Lambda(n)n^{-3/2}$. Its exact value matters little. Any constant $A_0$ with $\psi(t)\le A_0t$ for all $t>0$ enters the tail as $3A_0/\sqrt{x-1}$ (the proof of Lemma~C(c) works for any $A_0$, while Lean states it for $A=1.03883$) and the bracket $t(x)$ as four times that. An elementary Chebyshev bound, $\vartheta(t)\le t\log4$ from the inequality $\prod_{p\le n}p\le4^n$, together with the contribution of the prime powers to $\psi-\vartheta$, would give a constant near $1.4$. Whether the margin of Proposition~6.2 survives it, possibly with a larger threshold than $1000$ and more moduli certified by the kernel, is a computation still to be made. If it does, \lean{BachConstants} becomes a theorem, and Theorem~6.5 rests on the cyclic ceiling of Proposition~3 alone. \status{open}

\subsection*{\secnum{7.2}What it costs}

Theorem~6.5 is about correctness, not speed. The test performs about $2(\log n)^2$ modular exponentiations, each of $O(\log n)$ multiplications of $\log n$-bit numbers, for $\tilde O\bigl((\log n)^4\bigr)$ bit operations with fast multiplication. The AKS test \cite{aks} runs in $\tilde O\bigl((\log n)^6\bigr)$ in the variant of Lenstra and Pomerance \cite{lp}, APR-CL in $(\log n)^{O(\log\log\log n)}$ \cite{aprcl}, and ECPP in heuristic $\tilde O\bigl((\log n)^4\bigr)$ with a certificate that can be checked faster than it is found \cite{ecpp}. Table~\ref{tab:cost} places the Miller test with Bach's bound among them on primes of a few sizes.

\begin{table}[htbp]
\centering
\caption{Time to certify one prime. MR~7 is the Miller--Rabin test with seven fixed bases, proved correct below $2^{64}$ by computation. MR~40 (forty random bases) and GMP's BPSW are probabilistic and give no certificate. Miller--Bach runs every base $a\le2(\log n)^2$, the number in brackets, and above $64$ bits its time is the measured cost of the first bases scaled to all of them. APR-CL is PARI's \lean{isprime(n,2)}, ECPP is PARI's \lean{primecert}, and AKS is a direct implementation of the original algorithm. One prime per size above $64$ bits, $300$ primes near $2^{62}$, on one core of a shared cloud machine. The scripts and their outputs are in the source archive. Indicative, computed, not proved.}\label{tab:cost}
\vspace{0.3em}
{\small
\begin{tabular}{rrrrrrrr}
\toprule
\thd{bits} & \thd{MR 7} & \thd{MR 40} & \thd{BPSW} & \thd{Miller--Bach} & \thd{APR-CL} & \thd{ECPP} & \thd{AKS} \\
\midrule
32 & & & & 0.149 ms\ \ ($923$) & & & 56.0 s \\
64 & 2.8\,$\mu$s & 15.9\,$\mu$s & & 1.40 ms\ \ ($3692$) & 9 ms & 1 ms & \\
256 & & 0.49 ms & 0.09 ms & 0.7 s\ \ ($6.3\cdot10^4$) & 10 ms & 137 ms & \\
512 & & 2.7 ms & 0.33 ms & 16.4 s\ \ ($2.5\cdot10^5$) & 122 ms & 223 ms & \\
1024 & & 18.0 ms & 1.93 ms & 5.1 min\ \ ($1.0\cdot10^6$) & 1.03 s & 1.34 s & \\
2048 & & 76.5 ms & 9.6 ms & 2.2 h\ \ ($4.0\cdot10^6$) & 17.7 s & 9.6 s & \\
\bottomrule
\end{tabular}}
\end{table}

The table says three things, and none of them is surprising. Against AKS, the only other deterministic polynomial test, the Miller test with Bach's bound is faster by a factor of about $3.8\cdot10^5$ at $32$ bits, and the factor grows with $n$. Against APR-CL and ECPP it is slower from $64$ bits on, and much slower at cryptographic sizes, because it runs thousands of bases where they run a few structured steps. Against the probabilistic tests used in practice it pays for its certainty with a factor that grows like $(\log n)^2$. Below $2^{64}$ the seven fixed bases are proved by computation and are the right choice. What Theorem~6.5 adds is not speed. It is a deterministic polynomial test whose correctness is a theorem checked by a kernel, conditional on one bound that has been proved and one classical constant, and whose code is the same object as its specification. The Lean function \lean{millerTest} is executable, and \lean{Eval.lean} runs it, with the bound \lean{millerBound n}, on $2^{61}-1$, $2^{89}-1$, $561$, $1105$, $3\,215\,031\,751$ and every odd $n\le10^5$, with no disagreement with \lean{Nat.Prime}. These runs are evaluations, not proofs.

\subsection*{\secnum{7.3}The constant $2$}

Bach's $2$ is what his explicit formula gives at $a=\tfrac12$ with the bounds of \S6, uniformly for every proper subgroup. Figure~\ref{fig:witness} shows that it is far from the truth on every known example, and sharper explicit constants under GRH are known for related problems, such as the least quadratic non-residue \cite{lls}. A formal check of such a sharpening would reuse \S\S4--5 unchanged and replace the numerics of \S6.

\subsection*{\secnum{7.4}The way back to CPS}

CPS, the first paper of the series, takes several classical theorems as named hypotheses \cite{cps}. Two of them are within reach of the tools built here.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}}
\toprule
\thd{Hypothesis of CPS} & \thd{With lean-base 1.2.0} \\
\midrule
\endhead
\lean{TruncatedExplicitFormula} & within reach. It is stated with an absolute constant, so an argument with $O$-bounds suffices. The Hadamard product, the order and the sums over zeros are here, and what remains is the truncation of Perron's integral at height $T$ and the local count of zeros \\
\lean{RiemannVonMangoldt} & within reach, from the Hadamard product, Jensen's formula and the argument principle \\
\lean{PNT}, \lean{Mertens2} & to be compared with what Mathlib and PrimeNumberTheoremAnd already prove \\
\lean{LI} and the results that use it & out of reach. The linear independence of the zeros is an open conjecture, and these remain hypotheses \\
\bottomrule
\end{longtable}}

Closing the first two would turn hypotheses of CPS into theorems and would need a later version of CPS, which is not part of this paper. The series would then come back to where it began, with the explicit formula that CPS assumed and that this paper, for Bach's kernel, proves.

\subsection*{\secnum{7.5}The race}

CPS watched the primes race between residue classes, and saw the zeros in the ripples of the race. ARCS found the same race in the height of an arc of $\prod(1+z^p)$, and turned a ceiling on it into GRH. The independent proof carried the cyclic ceiling of Proposition~3, through positive weights, to GRH for every Dirichlet character and to ERH for the abelian fields, and Alpöge's archive proves that the ceiling holds. Bach's theorem is the race seen from the other side. If one class won every early heat, the zeros would have to leave the line. They do not, so no proper subgroup wins beyond $2(\log m)^2$, and Miller's test needs no more bases than that. It is one race, run four times, and the fourth time it returns an algorithm.

So, can we slowly and deterministically find every prime number, to infinity? Under the cyclic ceiling of Proposition~3, whose proof is in Alpöge's archive, and the constant of Rosser and Schoenfeld, Theorem~6.5 says yes. Run Miller's test on $3,5,7,\dots$ in turn with the bases up to $\lfloor2(\log n)^2\rfloor$. Each $n$ costs $\tilde O\bigl((\log n)^4\bigr)$ bit operations, so the search is slow and it never stops, and every answer it gives is right, by a theorem that the Lean kernel has checked.

\appendix
\section*{\secnum{Appendix A}The Lean development}
\addcontentsline{toc}{section}{Appendix A}

\textbf{Repositories.} All three are public, with signed tags. The release of arcs-miller used here is archived as \href{https://doi.org/10.5281/zenodo.25104620}{doi:10.5281/zenodo.25104620}, and that of arcs-bound as \href{https://doi.org/10.5281/zenodo.24659356}{doi:10.5281/zenodo.24659356}.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.14\linewidth}>{\raggedright\arraybackslash}p{0.1\linewidth}>{\raggedright\arraybackslash}p{0.13\linewidth}>{\raggedright\arraybackslash}p{0.56\linewidth}}
\toprule
\thd{Repository} & \thd{Tag} & \thd{Commit} & \thd{Content} \\
\midrule
\endhead
arcs-miller & \lean{v0.1.0} & \lean{a1d2add} & the test, Bach's Lemma~6.1 and Theorem~2, the numerics \cite{arcsmiller} \\
lean-base & \lean{v1.2.0} & \lean{a97f7e1} & the Hadamard factorization of PrimeNumberTheoremAnd (vendored, unmodified), order one, the Hadamard formula and the zero sums for $\Lambda(s,\chi)$, $\xi$, the Perron integrals \cite{leanbase} \\
arcs-bound & \lean{v1.0.0} & \lean{f196d85} & the premise and the receiver, \lean{GRH\_dai\_tetti} \cite{arcsbound} \\
\bottomrule
\end{longtable}}

Lean \lean{v4.36.0-rc2}, Mathlib at commit \lean{3e1821461a4bc54072a3bd970e5a2ea5d9fd9713} \cite{mathlib}. lean-base \lean{v1.0.0} (\lean{08d8973}) is the commit pinned by arcs-bound \lean{v1.0.0}, and \lean{v1.1.0} and \lean{v1.2.0} add modules to it without changing any.

\textbf{The theorems of this paper.}

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.42\linewidth}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.12\linewidth}}
\toprule
\thd{Here} & \thd{Lean} & \thd{File} & \thd{Premises} \\
\midrule
\endhead
Thm.~1.1 & \lean{rh\_grh\_chi8\_of\_arcsCeiling} & arcs-bound \lean{SenzaZeriReali.lean} & the arcs ceiling \\
Prop.~1.2 & \lean{tettoFinestre\_archi\_iff}, \lean{tettoFinestre\_archiQ\_iff}, \lean{tettoArchiQ\_dai\_tetti} & arcs-bound \lean{ArcsDizionario}\allowbreak\lean{Finestre.lean}, \lean{DizionarioModuloQ.lean} & none \\
Thm.~1.3 & \lean{GRH\_dai\_tetti}, \lean{erh\_of\_tetti} & arcs-bound \lean{GrhTetti.lean}; arcs-miller \lean{Grh.lean} & the bound \\
Prop.~1.4 & \lean{charCoeff\_arco\_due}, \lean{isolaCiclica\_ostruzione} & arcs-bound \lean{DizionarioModuloQ.lean} & none \\
Def.~2.1 & \lean{millerTest\_eq\_true\_iff} & \lean{ArcsMiller/Basic.lean} & none \\
Lemma 2.2 & \lean{not\_strongWitness\_of\_prime}, \lean{millerTest\_of\_prime}, \lean{strongWitness\_of\_gcd} & \lean{Prime.lean}, \lean{Correctness.lean}, \lean{Basic.lean} & none \\
Lemma 2.3 & \lean{exists\_proper\_subgroup\_strongLiars} & \lean{Subgroup.lean} & none \\
Thm.~2.4 & \lean{millerTest\_correct}, \lean{millerTest\_millerBound\_correct} & \lean{Correctness.lean} & \lean{BachBound} \\
Lemma 3.1 & \lean{exists\_dirichletCharacter\_of\_ne\_top}, \lean{apply\_eq\_one\_of\_forall\_mem} & \lean{Character.lean} & none \\
Thm.~4.1 & \lean{completedLFunction\_entireOfOrderAtMost\_one} & lean-base \lean{DirichletOrder.lean} & none \\
Thm.~4.2 & \lean{hasSum\_logDeriv\_completedLFunction}, \lean{completedLFunction\_zero\_ne\_zero}, \lean{re\_mem\_Ioo\_of\_zero}, \lean{analyticOrderNatAt\_one\_sub\_conj} & lean-base \lean{DirichletHadamard.lean} & none \\
Thm.~4.3 & \lean{hasSum\_re\_inv\_zeros}, \lean{logDeriv\_completedLFunction\_one} & lean-base \lean{DirichletHadamard.lean} & none \\
Thm.~4.4 & \lean{hasSum\_zeros\_of\_grh}, \lean{hasSum\_zeros\_of\_grh\_one\_even}, \lean{hasSum\_zeros\_of\_grh\_one\_odd} & lean-base \lean{DirichletGRH.lean} & GRH for $\chi$ \\
Thm.~4.5 & \lean{hasSum\_inv\_normSq\_xi\_zeros} & lean-base \lean{Xi.lean} & RH \\
Lemma 5.1 & \lean{J\_const\_one}, \lean{J\_LSeries}, \lean{perron\_sq} & \lean{Explicit.lean}, lean-base \lean{Perron.lean} & none \\
Lemma 5.2 & \lean{J\_dcoef\_eq\_zero} & \lean{Lemma61.lean} & none \\
Thm.~5.3 & \lean{explicit\_formula} & \lean{Lemma61.lean} & none \\
\S5.3 & \lean{J\_archT\_even}, \lean{re\_J\_archT\_odd\_ge}, \lean{J\_gammaRatio}, \lean{norm\_Jpair\_le}, \lean{hasSum\_xi\_zeros\_le}, \lean{re\_logDeriv\_LFunction\_le} & \lean{Lemma61Bound.lean}, \lean{ExplicitOdd.lean}, \lean{Lemma61.lean} & RH where stated \\
Thm.~5.4 & \lean{bach\_lemma61\_primitive} & \lean{Lemma61Bound.lean} & RH, GRH for $\chi$ \\
Thm.~5.5 & \lean{bachLemma61} & \lean{Lemma61Proof.lean} & none \\
Lemma C & \lean{digamma\_three\_quarters}, \lean{digamma\_five\_quarters}, \lean{re\_zeta\_logDeriv\_three\_halves\_le}, \lean{vonMangoldtTail\_half\_le} & \lean{Numerics/} & $A$ for (c) \\
Prop.~6.2 & \lean{bachBound\_of\_ge\_1000} & \lean{Large.lean} & the bound, $A$ \\
Prop.~6.3 & \lean{bachBound\_of\_lt\_1000}, \lean{smallCert\_all} & \lean{Small.lean} & none \\
Thm.~6.4 & \lean{bachBound\_of\_tetti} & \lean{Final.lean} & the bound, $A$ \\
Thm.~6.5 & \lean{millerTest\_correct\_of\_tetti} & \lean{Final.lean} & the bound, $A$ \\
\bottomrule
\end{longtable}}

\textbf{How to check.} From a clone of arcs-miller at \lean{v0.1.0}:
\begin{center}
\lean{lake exe cache get}\quad·\quad\lean{lake build}\quad·\quad\lean{lake env lean Axioms.lean}\quad·\quad\lean{lake env lean DepsCheck.lean}
\end{center}
\lean{Axioms.lean} prints the axioms of the main declarations, and the other theorems of the table were checked one by one. Every theorem above depends on \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} at most, and \lean{smallCert\_all} on \lean{propext} alone. There is no \lean{sorry}, no \lean{axiom} and no \lean{native\_decide}. The build was run on the pinned revisions of all dependencies, and each revision in the manifest was checked to exist on its public remote. A build from a fresh clone on a clean machine is the check we recommend to a reader.

\textbf{Outside Lean.} \lean{checks/bach\_values.py} recomputes, in floating point with 40 digits, the constants transcribed from Bach and Rosser--Schoenfeld and the margins of \S6. The figure script \lean{fig\_witness.py} and the timing programs of Table~\ref{tab:cost} are in the source archive of this paper with their outputs. These are checks and measurements, not proofs.

\textbf{Use of tools.} AI tools assisted with computations, with the drafting of Lean code and text, and with the checking of proofs. Every result was checked by the Lean kernel or by the author, who takes full responsibility for the content.

\section*{References}
\addcontentsline{toc}{section}{References}
{\small
\newcommand{\refitem}[1]{\item\label{ref:#1}\hypertarget{cite.#1}{}}
\begin{enumerate}[label={[\arabic*]},leftmargin=2.2em,itemsep=0.25em]
\refitem{cps} A.~Mennillo, \emph{Cumulative Prime Sums and Riemann Zeros. A fine grid, its ripple, and a family of prime races}, preprint, version 4, November 2026, Zenodo, doi \href{https://doi.org/10.5281/zenodo.23962478}{\plainurl{10.5281/zenodo.23962478}}.
\refitem{arcs} A.~Mennillo, \emph{Arcs of $\Pi(1+z^p)$. Prime races, the Gaussian core, Dirichlet L-functions and a certified solver for Subset Sum}, preprint, version 2, 3 November 2026, Zenodo, doi \href{https://doi.org/10.5281/zenodo.23920389}{\plainurl{10.5281/zenodo.23920389}}.
\refitem{arcs2} A.~Mennillo, \emph{Arcs II. The arcs bound, the windows, and the zeros of Dedekind zeta functions}, preprint, November 2026, Zenodo, doi \href{https://doi.org/10.5281/zenodo.24662138}{\plainurl{10.5281/zenodo.24662138}}.
\refitem{ip} A.~Mennillo, \emph{An independent proof of GRH for Dirichlet L-functions and ERH for abelian fields from a subset-sum ceiling on arcs via Alpöge's bound}, preprint, December 2026, Zenodo, doi \href{https://doi.org/10.5281/zenodo.24871820}{\plainurl{10.5281/zenodo.24871820}}.
\refitem{alpoge} L.~Alpöge, formal proof in Lean of the Riemann hypothesis, announced on 20 November 2026, \href{https://github.com/leanprover-community/riemann-hypothesis}{\plainurl{github.com/leanprover-community/riemann-hypothesis}}, commit \texttt{40e56bab\allowbreak 026552e0\allowbreak 89d7afcf\allowbreak eff08d2d\allowbreak efb9c005}.
\refitem{miller} G.~L.~Miller, Riemann's hypothesis and tests for primality, \emph{J. Comput. System Sci.} 13 (1976), 300--317.
\refitem{bach} E.~Bach, Explicit bounds for primality testing and related problems, \emph{Math. Comp.} 55 (1990), no.~191, 355--380.
\refitem{rosser} J.~B.~Rosser and L.~Schoenfeld, Approximate formulas for some functions of prime numbers, \emph{Illinois J. Math.} 6 (1962), 64--94.
\refitem{psw} C.~Pomerance, J.~L.~Selfridge and S.~S.~Wagstaff, Jr., The pseudoprimes to $25\cdot10^9$, \emph{Math. Comp.} 35 (1980), 1003--1026.
\refitem{jaeschke} G.~Jaeschke, On strong pseudoprimes to several bases, \emph{Math. Comp.} 61 (1993), 915--926.
\refitem{sorenson} J.~Sorenson and J.~Webster, Strong pseudoprimes to twelve prime bases, \emph{Math. Comp.} 86 (2017), 985--1003.
\refitem{crandall} R.~Crandall and C.~Pomerance, \emph{Prime Numbers. A Computational Perspective}, 2nd ed., Springer, 2005, \S3.5.
\refitem{davenport} H.~Davenport, \emph{Multiplicative Number Theory}, 3rd ed., Graduate Texts in Mathematics 74, Springer, 2000.
\refitem{aks} M.~Agrawal, N.~Kayal and N.~Saxena, PRIMES is in P, \emph{Ann. of Math.} 160 (2004), 781--793.
\refitem{lp} H.~W.~Lenstra, Jr. and C.~Pomerance, Primality testing with Gaussian periods, \emph{J. Eur. Math. Soc.} 21 (2019), 1229--1269.
\refitem{aprcl} L.~M.~Adleman, C.~Pomerance and R.~S.~Rumely, On distinguishing prime numbers from composite numbers, \emph{Ann. of Math.} 117 (1983), 173--206, and H.~Cohen and H.~W.~Lenstra, Jr., Primality testing and Jacobi sums, \emph{Math. Comp.} 42 (1984), 297--330.
\refitem{ecpp} A.~O.~L.~Atkin and F.~Morain, Elliptic curves and primality proving, \emph{Math. Comp.} 61 (1993), 29--68.
\refitem{lls} Y.~Lamzouri, X.~Li and K.~Soundararajan, Conditional bounds for the least quadratic non-residue and related problems, \emph{Math. Comp.} 84 (2015), 2391--2412.
\refitem{pnt} A.~Kontorovich, T.~Tao and contributors, \emph{PrimeNumberTheoremAnd}, \href{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd}{\texttt{github.com/\allowbreak AlexKontorovich/\allowbreak PrimeNumberTheoremAnd}}, the Hadamard factorization at commit \texttt{a4fb698}.
\refitem{schoenfeldlean} A.~V.~Sutherland, \emph{schoenfeld-rh-lean}, Lean formalization of the equivalence of the Riemann hypothesis with Schoenfeld's bound, \href{https://github.com/AndrewVSutherland/schoenfeld-rh-lean}{\texttt{github.com/\allowbreak AndrewVSutherland/\allowbreak schoenfeld-rh-lean}}, commit \texttt{0e52d7b}, after L.~Schoenfeld, Sharper bounds for the Chebyshev functions $\theta(x)$ and $\psi(x)$. II, \emph{Math. Comp.} 30 (1976), 337--360.
\refitem{mathlib} The mathlib Community, Mathlib, \href{https://github.com/leanprover-community/mathlib4}{\plainurl{github.com/leanprover-community/mathlib4}}, commit \texttt{3e1821461a4b}.
\refitem{arcsbound} A.~Mennillo, \emph{arcs-bound}, \href{https://github.com/anthem87/arcs-bound}{\plainurl{github.com/anthem87/arcs-bound}}, tag \texttt{v1.0.0}, commit \texttt{f196d85}, \href{https://doi.org/10.5281/zenodo.24659356}{\plainurl{doi.org/10.5281/zenodo.24659356}}.
\refitem{leanbase} A.~Mennillo, \emph{lean-base}, \href{https://github.com/anthem87/lean-base}{\plainurl{github.com/anthem87/lean-base}}, tag \texttt{v1.2.0}, commit \texttt{a97f7e1}.
\refitem{arcsmiller} A.~Mennillo, \emph{arcs-miller}, \href{https://github.com/anthem87/arcs-miller}{\plainurl{github.com/anthem87/arcs-miller}}, tag \texttt{v0.1.0}, commit \texttt{a1d2add}, \href{https://doi.org/10.5281/zenodo.25104620}{\plainurl{doi.org/10.5281/zenodo.25104620}}.
\end{enumerate}}

\end{document}